\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs}
\usepackage[letterpaper,textwidth=6.15in,textheight=9in,centering,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{143E62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfusetitle,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rk}{\operatorname{rank}_{\N}}
\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\bvec}[1]{\begin{pmatrix}#1\end{pmatrix}}

\newcommand{\F}{\mathbb F}
\newcommand{\im}{\operatorname{im}}
\newcommand{\GL}{\operatorname{GL}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Exact exceptional sets under shifts]{Exact exceptional sets for nonnegative integer rank\\
under symmetric shifts}
\author{Jennifer Voitle}
\makeatletter
\let\IEPMsetauthors\@setauthors
\renewcommand{\@setauthors}{\vspace{-4pt}\IEPMsetauthors\vspace{-6pt}}
\makeatother
\dedicatory{Independent Researcher, IEPM}
\date{21 December 2026 (revision 4)}
\thanks{Computational certificates accompany this paper. AI systems were used for discovery, proofs, writing and checking. See the disclosure at the end.}
\hypersetup{pdftitle={Exact exceptional sets for nonnegative integer rank under symmetric shifts},pdfauthor={Jennifer Voitle}}
\begin{document}
\begin{abstract}
For a symmetric integral matrix $W$, we study the integers $N$ at
which $NJ+W$ has nonnegative integer rank greater than ordinary rank,
where $J$ is the all-ones matrix.
At order four we give integral Gram examples with exceptional sets
eventually equal to the powers of three, five and 29. For every
$m\ge4$ a construction with zero on a facet realizes, at order
$m+2$, the integers supported on the
primes dividing $m$, up to finitely many terms. We determine how
moving one point affects this construction.

For $W=YGY^{\mathsf T}$, suppose $G$ is symmetric, integral and
unimodular of order $k\ge2$, the rows of $Y$ generate $\Z^k$ and
zero lies in the interior of their convex hull. We give a finite test
for eventual equality of two such rank sequences.
When they disagree infinitely often, the disagreement count through
$x$ is asymptotic to a positive constant times $x$, $x/\log x$ or
$\log x$. All three scales occur at order four. Two examples agree
from $5658$ onward and disagree at $5657$. In another pair an
integral change of coordinates $X_D=UX_CU\tr$ preserves all signed
products, yet one forced negative entry separates the nonnegative
integer ranks of $X_C$ and $X_D$ for infinitely many parameters.

We also construct pairs of stationary Markov chains with the same
spectrum and the same law for every observed word when three states
share a label. With fixed private uniform draws, exact simulation of
one transition from a known state requires three messages for one
chain and four for the other.
\end{abstract}
\maketitle
\vspace{-15pt}
\section{Introduction}
Let $\N=\{0,1,\ldots\}$. The \emph{nonnegative integer rank} $\rk X$ is the
least inner dimension, or \emph{width}, of a product $X=AB$ over $\N$.
We allow independent factors even when $X$ is symmetric. Write
$\rank X$ for ordinary rank and $J$ for the all-ones matrix. We study
\[
                X_N=NJ+W,\qquad N=N_0+c,\quad c\in\N,
\]
where $W$ is symmetric and integral and $X_N$ is nonnegative.
Call $N$ \emph{exceptional} if $\rk X_N>\rank X_N$. In our main
examples the order is $r+1$ and the ordinary rank is $r$, so
exceptionality is equivalent to nonnegative integer rank $r+1$.
Throughout, $N$ denotes the parameter before translating by $N_0$.

\subsection*{What can an observer infer?}
Suppose a detector reports the same symbol for three states of a
Markov chain. Even if we know the probability of every finite record
it can produce, can we determine the cost of simulating the underlying
chain? Consider an encoder that knows the current state and sends a
single message to a decoder that must sample the next state exactly.
Each has an independent uniform draw of prescribed size.

Counting the encoder's choices and the decoder's outputs gives two
nonnegative integer matrices. Their product records the number of
draw pairs producing each transition, and their inner dimension counts
the available messages. The fixed draw sizes also prescribe row sums.
In Appendix~\ref{sec:observations} we exhibit chains for which a rank
obstruction changes the minimum number of messages even though every
observed word has the same probability in both chains.

\subsection*{An example with a sharp starting point}
For the matrix
\[
       W=\bvec{85&-13&70&2\\-13&2&-11&0\\70&-11&65&-6\\2&0&-6&8},
\]
the ordinary rank is three throughout $N\ge13$. From $N=440$ onward,
the exceptional integers are exactly the powers of 29. The cutoff is
sharp because $439$ is exceptional.

Theorem~\ref{thm:29} proves the rule for $N\ge699$.
Proposition~\ref{prop:439} settles the remaining interval $13\le N\le698$.
Two consecutive multiples of 29 illustrate why divisibility alone
does not suffice. We have
\[
    \rk X_{841}=4,\qquad \rk X_{870}=3
    \qquad(841=29^2,\quad 870=29\cdot30).
\]
Starting at $N_0=841$ translates the result into a rule for shifts. Subtracting
$841$ from $29^2,29^3,29^4$ gives the first three exceptional shifts
$c=0,23\,548,706\,440$.

\subsection*{Main results}
A leading term for the count can miss infinitely many exceptions.
For instance, removing the powers of two from $\{2^i3^j:i,j\ge0\}$
leaves the leading term unchanged. We ask which individual integers occur.

Write $R_m(N)$ for the largest divisor of $N$ coprime to $m$.
We say that $N$ is \emph{supported on $m$} if $R_m(N)=1$, that is,
if every prime divisor of $N$ divides $m$. This includes $N=1$.

\emph{Prescribing the exceptional integers.}
At order four, a second integral Gram example has exactly the positive
powers of three as exceptions throughout $N\ge2$
(Theorem~\ref{thm:threefour}). For every $m\ge4$ we construct
two families of order $m+2$, one indefinite and one with an integral
Gram perturbation. In both families, for all sufficiently large $N$,
\[
              \rk X_N=m+2\quad\Longleftrightarrow\quad R_m(N)=1 .
\]
Some of the allowed primes may have exponent zero
(Theorem~\ref{thm:exact}). For $m=6$ the least starts in our two
order-eight examples are $48$ and $32$, respectively
(Section~\ref{sec:finite}). The order-32 starts in
Section~\ref{sec:seed32} are sufficient bounds.

\emph{Changing one point.}
The general construction appends a point to a fixed configuration
containing a simplex. Moving that point can change the rank on infinitely
many powers of one prime, even when the form and the gcd test are fixed.
For instance, at $m=30$ the two choices in Section~\ref{sec:rescue} give
ranks $31$ and $32$ at the same $N=25^k$ for all sufficiently large $k$
(Theorems~\ref{thm:rescue} and~\ref{thm:power}).

\emph{Where the change can occur.}
On supported integers with two sufficiently large, distinct prime-power
parts, the higher rank occurs exactly when $\gcd(m,1+\rho N)=1$,
where $\rho$ depends only on the base form. Apart from finitely many
inputs, deviations on the supported set lie on finitely many sequences
$N=Az^k$. On each sequence the rank is eventually periodic in $k$
(Theorem~\ref{thm:rays}). Thus changing the point affects the count
through $x$ by at most $O(\log x)$ on this set
(Corollary~\ref{cor:corr}). The finite test of Theorem~\ref{thm:catalog}
has an odd cycle description at complementary modulus two
(Theorem~\ref{thm:cycle}). At modulus three, in the intermediate case,
every singleton subset works eventually and at most one pair does
(Theorem~\ref{thm:sub3}).

\emph{Comparing two sequences.}
When zero lies in the interior of the convex hull we can use two
strictly positive directions. Under the integral span and unimodularity
hypotheses in Section~\ref{sec:interior}, the rank agrees with a
computable periodic function apart from finitely many terms and two
kinds of families. These are fixed multiples of primes in residue
classes and fixed multiples of prime powers with periodic exponents
(Theorem~\ref{thm:description}). This gives a decision procedure for
eventual agreement and, in the affirmative case, the last disagreement
(Theorem~\ref{thm:compare}).

Sections~\ref{sec:oneentry}--\ref{sec:ten} illustrate the distinction
between signed and nonnegative products. The least difference-lattice
index realizing the powers of five in the planar interior setting
with unimodular form and at least four distinct points is ten.
At this index the example in Theorem~\ref{thm:minimum} has least
start $114$. Proposition~\ref{prop:twentyfive} gives a second example
of index 25. Appendix~\ref{sec:tables} gives a terminating construction
of the table of minimal pairs under a two-sided positivity hypothesis,
also for rectangular matrices.

\emph{Recovering a transition matrix.}
Theorem~\ref{thm:sensors} also explains the role of the number of
states that share a label. For two pooled states we determine exactly
when words of length at most four suffice to recover the matrix
without spectral data. In the remaining case its trace suffices.

\begin{center}
\small
\begin{tabular}{@{}llrl@{}}
\toprule
Order-four example & Eventual exceptions & Least start & Result\\
\midrule
Boundary triangle & powers of $3$ & $2$ & Theorem~\ref{thm:threefour}\\
Index $10$ & powers of $5$ & $114$ & Theorem~\ref{thm:minimum}\\
Index $25$ & powers of $5$ & $5658$ & Proposition~\ref{prop:twentyfive}\\
Index $29$ & powers of $29$ & $440$ & Proposition~\ref{prop:439}\\
\bottomrule
\end{tabular}
\end{center}
Here the least start is taken in the entrywise nonnegative domain
of the given matrix, with no change of origin.

\subsection*{Context and dependence on earlier work}
For real nonnegative factors the corresponding minimum width is
the nonnegative rank studied by Cohen and Rothblum~\cite{CR}.
Requiring integral factors can increase that width. Gouveia and
Wiebe~\cite{GWslack} identify the nonnegative integer rank of a
positive affine semigroup's slack matrix with its minimum lift size.
Their later paper gives a shifted family $tJ+ww\tr$ with
$w=(1,0,-1)\tr$ and $t\ge1$ whose ordinary and nonnegative integer
ranks remain two and three, respectively~\cite[Example 2.4]{GW}.
We ask which parameters are exceptional when that pattern varies.

Two results of the companion preprint~\cite{I} give context.
First, among
strictly positive symmetric integral inputs with consecutive shifts,
the least order for an exceptional count asymptotic to
$C(\log x)^j$, $C>0$, is $m_j+2$, where $m_j$ is the product of the
first $j$ primes ($j\ge1$)~\cite[Theorem 11.1]{I}. Hence the order-four
examples and the constructions at $m=m_j$ for $j\ge2$ attain the
minimum. The powers of two occur at order four by
\cite[Corollary 13.3]{I}. Second, the original height-$m$ construction
has a counting formula, recalled at the end of Section~\ref{sec:face}.
The proofs of the exceptional sets in Sections~\ref{sec:29}
and~\ref{sec:threefour} do not require these minimum-order bounds.

The cofactor question in \cite[\S14]{I} motivates
Theorem~\ref{thm:exact}. In the original construction, even the
parameters divisible by all primes of $m$ can have several exceptional
cofactors. For $m=6$, Proposition~\ref{prop:f15} forces higher rank at
$5\cdot6^k$ for all sufficiently large $k$, since it requires
$p\ge6$ while $p\mid5$ in any lower-rank product. The new construction
gives lower rank there and higher rank on the entire supported tail.

\subsection*{Guide to the proofs}
Sections~\ref{sec:29} and~\ref{sec:threefour} treat powers of 29 and
three directly. Sections~4--13 study a simplex facet and the effect of
moving one point. Sections~14--18 develop the interior comparison
and return to order four for powers of five. Readers interested in
simulation can go directly to Appendix~\ref{sec:observations}, which
uses Lemma~\ref{lem:dir} for the lower bound.

\section{An order-four Gram matrix for powers of 29}\label{sec:29}
\begin{theorem}\label{thm:29}
Let
\[
 Y=\bvec{-7&6\\1&-1\\-4&7\\-2&-2},\qquad W=YY\tr,\qquad X_N=NJ+W.
\]
For every integer $N\ge699$,
\[
 \rank X_N=3,\qquad
 \rk X_N=\begin{cases}4&N=29^k,\\3&\text{otherwise}.\end{cases}
\]
Every positive power of $29$ is exceptional. Proposition~\ref{prop:439}
settles every smaller admissible input. The order is minimal for
symmetric inputs with consecutive
shifts and logarithmic exceptional growth.
\end{theorem}
\begin{proof}
Write $y_i\tr$ for the rows of $Y$. The first three rows of
$[\1\ Y]$ have determinant 29. They satisfy
$3y_1+25y_2+y_3=0$ in the last two coordinates, and
$y_4=y_1+y_2-y_3$. The least entry of $X_N$ is $N-13$.
The Gram representation gives the ordinary rank whenever $N>0$.

\emph{Exclusion at powers.}
Suppose $N=29^k$, $k\ge1$, and $X_N=AB$ at width three. Write
$A_i$ for row $i$ and $B_i$ for column $i$ of the respective factors.
The weighted sums
\[
 3A_1+25A_2+A_3=g t\tr,\qquad
 3B_1+25B_2+B_3=f s
\]
define primitive integral $t,s$ with $g,f>0$. Both vectors are strictly
positive. Indeed the leading three-by-three block of $X_N$ is
invertible, so no coordinate vanishes throughout either leading block
of factors. Multiplication gives
\begin{gather*}
 As=p\1,\qquad t\tr B=q\1\tr,\qquad p=29N/f,\qquad q=29N/g,\\
 h=t\tr s,\qquad gh=29p,\qquad fh=29q,\qquad pq=hN .
\end{gather*}
Thus $p,q$ are powers of 29, allowing exponent zero. The identity
$h=pq/N$ makes the integer $h$ a power of 29 as well. Since
$h\ge3$, it follows that $29\mid h$. Modulo 29 the first two rows of $Y$
form an invertible matrix $M$. Since $29\mid N$, the corresponding
principal minor of $X_N\equiv YY\tr$ is $(\det M)^2\ne0$ in $\F_{29}$,
and the two columns of $Y$ give the matching upper bound. If $29$ divided both
$p$ and $q$, then both factors would have rank two modulo 29 by
primitivity. The image of $B$ would be $t^\perp$, containing the
nonzero kernel vector $s$ of $A$. The product would have rank at
most one. Thus $p=1$ or $q=1$. In the first case the four distinct
rows of $A$ must be coordinate rows, as $s$ is strictly positive.
There are only three. Transpose for the second case. Distinctness
follows from the four distinct $y_i$ and full column rank of $Y$.

\emph{Products away from powers.}
Write $N=PQ$, with $Q$ the full power of 29 in $N$ and $P>1$.
For each nonzero residue of $P$ we give three initial products.
An initial product at $(p,q)$ has
\begin{equation}\label{eq:seed29}
 AB=pqJ+W,\qquad As=p\1,\quad t\tr B=29q\1\tr,\quad t\tr s=29,
 \qquad A,B\ge0,\quad s,t>0
\end{equation}
over the integers. Replacing $A$ by $A+j\1 t\tr$ and $B$ by
$B+l s\1\tr$ gives the product at $(p+29j,q+l)$ for all $j,l\in\N$.
The three rows of the table use the smallest $p\ge p_0$ in the chosen
residue.
\[
\begin{array}{c|rr|l}
 &p_0&q&\text{range used}\\\hline
 {\rm I}&699&1&Q=1\\
 {\rm II}&15&29&Q=29\\
 {\rm III}&2&841&Q\ge841
\end{array}
\]
In row II the hypothesis $N\ge699$ gives $P\ge25$.
In every row $P\ge p_0$, so the least eligible $p$ in the class of
$P$ satisfies $p\le P$. We may therefore take $j=(P-p)/29$
and $l=Q-q$, both nonnegative. Here are the complete data to check
the 84 identities, using only inverses of order three.
Within each block below the first line lists the indices for residues
$1,\ldots,14$, and the second line those for $15,\ldots,28$.
\[
\setlength{\arraycolsep}{3.3pt}
\begin{array}{c|rrrrrrrrrrrrrr}
 {\rm I}&1&9&2&8&1&2&2&3&1&2&6&3&1&2\\
          &6&3&1&4&1&3&1&4&5&3&7&4&5&2\\
 {\rm II}&2&1&5&1&23&10&6&8&23&4&1&3&3&12\\
          &2&22&23&23&20&1&19&7&4&1&24&21&28&24\\
 {\rm III}&2&1&2&1&15&15&1&2&15&2&1&1&1&1\\
           &2&2&2&15&1&1&1&5&1&1&15&1&15&1
\end{array}
\]
In row I, use the indicated index in the following list of quadruples,
numbered from one, reading each row from left to right and the rows from top to bottom.
\[
\begin{array}{rrr}
(-1,0,0,-1)&(-1,-1,0,1)&(-2,-1,-1,-1)\\
(-1,-1,-1,0)&(-1,1,0,-1)&(-2,-1,1,0)\\
(-1,0,0,1)&(-3,-2,-2,-1)&(-5,-3,2,1)
\end{array}
\]
For a quadruple $(a,b,c,d)$ form $L$ with rows $(a,b),(c,d)$ and
$(-a-c,-b-d)$. Take $t=\1_3$, $s$ the componentwise least
nonnegative residues of $pL(-7,-8)\tr$ modulo 29, and
$B=s\1\tr+LY\tr$. Put $X=pqJ+W$ and
$A=X_{:,1:3}(B_{:,1:3})^{-1}$.

In rows II and III take $s=\1_3$. For index $i$ use the row pair
\[
 (x,y)=\begin{cases}
 ((-1,0,1),(i-1,-1,2-i))&1\le i\le14,\\
 ((-1,1,0),(i-15,14-i,1))&15\le i\le28 .
 \end{cases}
\]
Take $t\tr$ to be the least nonnegative residues of
$p^{-1}(3x+25y)$ modulo 29 and $u=(pt\tr-3x-25y)/29$.
Use rows $u+x,u+y,u,u+x+y$ for $A$, and
$B=(A_{1:3,:})^{-1}X_{1:3,:}$.

For clarity, the finite verification of~\eqref{eq:seed29} for each
of the three lines gives 28 nonsingular systems, 28 integral
nonnegative products and 28 valid direction pairs. One can check
each inverse by replacing the appropriate column of the system
matrix by the right-hand side and dividing the determinant by the
original determinant. The fourth row or column follows from the
displayed affine relation. The program \texttt{prime29.py} in the
supplement also checks the full products and both increments.
The minimum order follows from~\cite[Theorem 11.1]{I}, since the count
for a fixed start is $\log x/\log29+O(1)$.
\end{proof}

\begin{proposition}[Complete exceptional set for the 29 example]\label{prop:439}
For every $N\ge13$, the integer rank is four precisely when $N$ is a
positive power of $29$ or belongs to the following set of $51$ integers.
\[
\begin{gathered}
 13\text{--}24,\ 26,27,31,33,37,41,43,47,49,51,53,57,59,61,67,69,71,73,\\
 87,89,93,103,107,109,113,127,149,157,163,167,169,211,223,227,263,281,379,397,439.
\end{gathered}
\]
In particular $440$ is the least start for the pure powers rule.
A width-three product with $h=29^2$ exists precisely for
$N\equiv10\pmod{29}$ in this domain.
\end{proposition}
\begin{proof}
We first reduce the search for an obstruction to small systems of
order three. Take $s,t,p,q,h,f,g$ as in Theorem~\ref{thm:29}.
Their definitions, positivity and identities hold for arbitrary
$N\ge13$ at width three. Distinctness of the rows gives $p,q>1$.

\emph{The two possible pairings.}
Subtract row three from the first two rows of $A$, and column
three from the first two columns of $B$. The resulting difference
matrices multiply to a matrix of determinant $29^2$, since the
two differences of the $y_i$ have determinant of absolute value 29.
Their signed maximal minors are integral multiples of $s$ and $t$
respectively, by primitivity. Cauchy--Binet gives $h\mid29^2$.
Thus $h=29$ or $29^2$.

The leading two-by-two minor of $X_N$ is $113N+1$. It vanishes
modulo 29 exactly when $N\equiv10$. Otherwise the modular rank is
two since the leading three-by-three determinant is $29^2N$ and
the fourth row and column are determined by the first three.
As in Theorem~\ref{thm:29}, the two weights $p,q$ cannot then both
be divisible by 29. This excludes $h=29^2$ by $gh=29p$, $fh=29q$.

Conversely every $N\ge13$ in the residue $10$ is $39+29j$ for
$j\in\N$. Use
\[
 A_0=\bvec{7&18&5\\2&2&35\\7&13&7\\2&7&33},\qquad
 B=\bvec{10&3&13&0\\3&0&1&2\\0&1&0&1},\qquad
 t=\bvec{2\\3\\23},\quad s=\bvec{118\\10\\25}.
\]
Here $A_0B=X_{39}$, $t\tr B=29\1\tr$ and $t\tr s=841$.
For $A=A_0+j\1 t\tr$ the weighted sums defining the directions
are $Nt\tr$ and $s$. Hence $AB=X_N$ with the stated pairing.

\emph{A finite test outside this residue.}
Now $h=29$. Since $pq=29N$, transpose as necessary to obtain
\[
        p=P>1,\quad (P,29)=1,\quad q=29Q,\quad PQ=N.
\]
Then $g=P$, $f=29Q$ and each entry of $s,t$ is between 1 and 27.
Write $A',B'$ for the leading square blocks of order three.
The row space of $X_N$ and the weighted mean give
$B=Qs\1\tr+L Y\tr$. The first two $y_i$ form an integral basis,
so $L$ is integral. As $t\tr[s\ L]=(29,0,0)$ and $t$ is primitive,
$29\mid\det[s\ L]$. Thus $29^2Q\mid\det B'$.
From $A's=P\1$ and primitivity, $P\mid\det A'$.
The product of the two determinants is $29^2N$, so
\[
                |\det A'|=P,\qquad |\det B'|=29^2Q .
\]
Comparing coefficients gives $AL=Y$. For $v=(-7,-8)\tr$ we have
$Yv\equiv\1\pmod{29}$. Inverting $A'$ modulo 29 now gives
$s\equiv PLv\pmod{29}$.

Each column of $A$ and row of $B$ has the form $(a,b,c,a+b-c)$
up to transposition. We enumerate the following candidates.
\begin{itemize}
\item If $P\le13$, take columns of $A$ with entries in $[0,P]$
and $3a+25b+c=Pu$ for $1\le u\le27$. The bound follows from
$As=P\1$, and $u$ is the corresponding coordinate of $t$.
\item Otherwise take rows of $B$ with entries in $[0,29Q]$ and
$3a+25b+c=29Qu$ for $1\le u\le27$. Here $u$ is the coordinate
of $s$. Keep the row only if $u\equiv P(-7x-8y)\pmod{29}$ with
\[
       x=-(a-Qu)-6(b-Qu),\qquad y=-(a-Qu)-7(b-Qu).
\]
Indeed $(x,y)$ is its row of $L$.
\end{itemize}
For each unordered triple require the indicated absolute determinant
on the first three coordinates. Solve the other factor using that
block and reject if any entry is negative or nonintegral. This is
exhaustive since the order of the inner coordinates is immaterial.

\emph{Finite verification.}
All 51 displayed integers are outside the residue 10.
Trying every split above on these integers gives the following totals
in \texttt{complete29.py}. In the second row $Q\le3$ throughout.
\[
\begin{array}{lrrrr}
\toprule
 &\text{splits}&\text{triples}&\text{correct determinant}&\text{completions}\\
\midrule
 A\text{ columns}&39&2\,564\,202&86\,185&0\\
 B\text{ rows}&53&3\,979\,846&95\,243&0\\
\bottomrule
\end{array}
\]
At $439$ alone the row test leaves 13 rows and 57 determinant
survivors. As a cross-check, dropping the congruence on $L$ and
keeping only the range and divisibility of the weighted sum by 29
leaves 622 rows. The separate check \texttt{alternate439.cpp}
tries all $39\,913\,740$ triples and rules out all $38\,417\,112$
nonsingular ones.

A further check, \texttt{small\_side29.cpp}, covers all 51 listed
values using the reduction to $h=29$ and the linear identities.
Orient the product so that $2\le p\le q$. Then $p\mid29N$ and
$p^2\le29N$. Each column of $A$ has the form $(a,b,c,a+b-c)\tr$
with entries in $[0,p]$ and $p\mid 3a+25b+c$, since $g=p$.
For each of the 93 choices of $(N,p)$,
consider triples of columns and solve for $B$ when the leading
block is nonsingular. One may discard a pair if the four
Cramer numerators for the third coefficient have both signs, since
they share a denominator. No triple gives a nonnegative integral $B$.
This check uses neither the prescribed value of $|\det A'|$ nor
the congruence on $L$.

For the positive certificates, the interval $13\le N\le439$
contains 375 inputs outside the list and the power $29$.
The product at 39 covers 14 of these. Another 29 products are given
in \texttt{extra29.json}. The remaining 332 use the initial products
of Theorem~\ref{thm:29}. For every positive integer split $N=PQ$ with $P>1$ and
$\gcd(P,29)=1$, try all
three products at $P\bmod29$, allowing negative increments
$j=(P-p)/29$, $l=Q-q$ whenever the updated factors are nonnegative.
The identity is polynomial in the increments. Here $(p,q)$ denotes
the seed parameters of~\eqref{eq:seed29}.
The same procedure on $440\le N\le698$ covers all but $443$,
for which the factors are
\[
 \bvec{15&17&30\\33&15&13\\16&17&28\\32&15&15},
 \qquad
 \bvec{5&4&1&8\\9&20&24&5\\10&1&3&8}.
\]
The checks \texttt{complete29.py} and \texttt{boundary29.py}
multiply out all 634 products. Theorem~\ref{thm:29} covers the
remaining inputs.
\end{proof}

\subsection*{Why width three fails at 439}
The smallest entry of $X_{439}$ is $426$. Why should three components
still be insufficient? In fact, we can meet either constraint on the
factors separately. We can keep both factors nonnegative if we allow
fractions, and we can keep both integral if we allow negative entries.
It is the simultaneous requirement that costs a fourth component.

\emph{An integer midpoint.}
For three consecutive shifts we can keep the same left factor. Put
\[
 C=\bvec{0&1&1\\1&0&1\\1&1&0\\0&0&2},\qquad
 D_{438}=\bvec{205&221&211&215\\303&206&292&217\\220&219&216&223}.
\]
Direct multiplication gives $CD_{438}=X_{438}$. Each row of $C$
sums to two. Hence, with $J_{3,4}$ the all-ones matrix of the indicated size,
\[
 D_N=D_{438}+\tfrac{N-438}{2}J_{3,4},\qquad CD_N=X_N.
\]
The first three rows of $C$ have determinant two, so this right factor
is unique for the chosen $C$. Moving from $438$ to $440$ adds one to
every entry of $D_{438}$. Halfway there, all twelve entries are
half-integers, although the product is integral.

\begin{figure}[!ht]
\centering
\definecolor{midorange}{HTML}{B54A13}
\definecolor{gridgray}{HTML}{A0B3C3}
\setlength{\unitlength}{1pt}
\begin{picture}(428,137)
\small\sffamily
\color{gridgray}\linethickness{0.55pt}
\put(37,26){\line(1,0){119}}\put(37,110){\line(1,0){119}}
\put(54,10){\line(0,1){116}}\put(138,10){\line(0,1){116}}
\put(54,110){\circle*{4}}\put(138,26){\circle*{4}}
\color{ink}
\put(32,26){\makebox(0,0)[r]{221}}\put(32,110){\makebox(0,0)[r]{222}}
\put(54,4){\makebox(0,0){205}}\put(138,4){\makebox(0,0){206}}
\put(4,132){\makebox(0,0)[l]{$(D_N)_{12}$}}
\put(164,4){\makebox(0,0)[l]{$(D_N)_{11}$}}
\linethickness{1.1pt}\put(54,26){\line(1,1){84}}
\put(54,26){\circle*{8}}\put(138,110){\circle*{8}}
\put(65,17){\makebox(0,0)[l]{438}}\put(127,119){\makebox(0,0)[r]{440}}
\color{midorange}\put(96,68){\circle*{11}}\color{white}\put(96,68){\circle*{6}}
\color{midorange}\put(107,65){\makebox(0,0)[l]{\bfseries 439}}
\color{ink}\put(205,2){\makebox(223,132)[c]{\normalfont\small
\begin{tabular}{@{}ccc@{}}
\toprule
$N$ & Entries of $D_N$ & $\rk X_N$\\
\midrule
$438$ & Integers & $3$\\[3pt]
\textcolor{midorange}{$439$} & Half-integers & \textcolor{midorange}{$4$}\\[3pt]
$440$ & Integers & $3$\\
\bottomrule
\end{tabular}}}
\end{picture}
\caption{Two entries of the unique right factor for fixed $C$.
The open circle lies halfway between lattice points. This rules out
$C$ at $439$. Proposition~\ref{prop:439} rules out every other
width-three choice as well.}\label{fig:mid439}
\end{figure}

Thus even on this line of positive symmetric matrices of ordinary
rank three, the integer midpoint of two matrices of nonnegative
integer rank three can have nonnegative integer rank four.
An interpolation of feasible solutions would miss the extra component.

\emph{Why the powers of 29 are different.}
At $439$ there is one admissible arithmetic split, and we still have
to check its geometry. At $N=29^k$ with $k\ge1$ there is no split to
check. The proof of Theorem~\ref{thm:29} forces one of the two
weighted sums to equal one, leaving only three coordinate vectors
for four distinct rows or columns. Increasing $k$ never removes this
obstruction.

\emph{Geometry over the reals.}
Adding $NJ$ translates all rows by the same vector, so every row
difference stays fixed. To see how much room a nonnegative real
factorization has, take the triangle with vertices
\[
 z_1=(-7,-2),\qquad z_2=(7,-2),\qquad z_3=(-7,12).
\]
Each $y_i$ lies in it, since its coordinates satisfy $x\ge-7$,
$y\ge-2$ and $x+y\le5$. For $y_i=(x,y)$ its barycentric coordinates are
\[
 (\lambda_{i1},\lambda_{i2},\lambda_{i3})
   =\tfrac1{14}(5-x-y,\ x+7,\ y+2).
\]
They are nonnegative and sum to one. Since $y_i=\sum_h\lambda_{ih}z_h$,
\[
 (X_{439})_{ij}=\sum_{h=1}^3\lambda_{ih}(439+z_h\cdot y_j).
\]
Each $439+z_h\cdot y_j$ is positive since $|z_h\cdot y_j|\le 7(7+12)<439$. The three vertices thus give
three common row patterns, and each target row is a convex combination
of them. The coefficients need not be integers.

\emph{What integrality changes.}
The original triangle has the asymmetric balance
$3y_1+25y_2+y_3=0$. Its weights sum to $29$, the same number that
enters the constraint $pq=29N$ above. Since $439$ is prime and
$439\equiv4\pmod{29}$, the only possible split after transposition
is $P=439$, $Q=1$. In particular $q=29$ bounds every entry of $B$.
Primality restricts the search to this split. The geometry of the
rows then determines whether the complementary coefficients can
all be nonnegative.

\emph{How close is the best candidate?}
Let $\mathcal B$ consist of the $57$ determinant survivors at $439$,
one per unordered triple. For $N_j=439+29j$ and $B\in\mathcal B$,
let $A_j(B)$ be the unique solution of $A_j(B)B=X_{N_j}$, obtained
from the first three columns. The fourth column follows by the same
linear relation on both sides. For $0\le j\le3$ all these solutions
are integral. We measure the worst coefficient in the best solution by
\[
 \mu_j=\max_{B\in\mathcal B}\ \min_{i,h}(A_j(B))_{ih}.
\]
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$N_j$ & 439 & 468 & 497 & 526\\
\midrule
Best minimum entry $\mu_j$ & $-3$ & $-2$ & $-1$ & $0$\\
Feasible triples in $\mathcal B$ & 0 & 0 & 0 & 1\\
Nonnegative integer rank of $X_{N_j}$ & 4 & 3 & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
One triple attains all four maxima. At $j=0$ it gives
\[
 A_0(B)=\bvec{16&48&-3\\15&10&18\\16&45&-2\\15&13&17},
 \qquad B=\bvec{8&27&26&9\\9&0&2&7\\12&2&1&13}.
\]
Each column of $B$ sums to $29$. Adding one to every entry of
$A_0(B)$ therefore adds $29$ to every entry of the product. After
three steps the smallest coefficient reaches zero.

\emph{Why the distinction matters for optimization.}
At $439$ the search is exhaustive, so $\mu_0=-3$ certifies infeasibility
at width three. At $468=2\cdot234$ and $497=7\cdot71$ the displayed
splits already give feasible products outside $\mathcal B$.
An optimizer that kept only the original triples would therefore
overestimate the required width at both parameters. The margin
measures feasibility within a specified family. To use a negative margin as a certificate for the full problem,
one must also rule out solutions outside that family.
The supplement's \texttt{margin29.py} checks the table and both
alternative products by exact arithmetic.

\section{Exactly the powers of three at order four}\label{sec:threefour}

Here the origin lies on an edge of the convex hull. This permits a
zero in a primitive direction, so the argument at powers needs one
additional step. Three formulas suffice for all the remaining inputs.

\begin{theorem}\label{thm:threefour}
Let
\[
 Y=\bvec{2&0\\-1&0\\1&1\\0&2},\qquad
 X_N=NJ+YY\tr,\qquad
 M=X_3=\bvec{7&1&5&3\\1&4&2&3\\5&2&5&5\\3&3&5&7}.
\]
For every integer $N\ge2$, the ordinary rank is three and
\[
 \rk X_N=\begin{cases}
 4& N=3^k,\quad k\ge1,\\
 3&\text{otherwise}.
 \end{cases}
\]
Thus the positively started sequence $M+cJ$, $c\ge0$, has
$E(x)=\lfloor\log_3(x+3)\rfloor$ for $x\ge0$. Its order is least
possible among symmetric consecutive examples, even if the integral
Gram condition is dropped.
\end{theorem}
\begin{proof}
Write $x,d$ for the two columns of $Y$. The first three rows of
$[\1\ Y]$ have determinant $-3$, so the rank assertion follows from
the Gram representation with diagonal weights $N,1,1$. The least
entry is $N-2$.

\emph{Three constructions.} Write $N=PQ$ where $Q$ is the full
power of three in $N$. Suppose $P>1$. In the following table the
left triple is row $i$ of $A$ and the right triple lists column $j$
of $B$. Use $(x,d)=(x_i,d_i)$ on the left and $(x_j,d_j)$ on the
right. Residues of $P$ are modulo three.
\[
\begin{array}{c|c|c}
 &A_{i:}&B_{:j}\tr\\\hline
 P\equiv2&
 ((P+2x-d)/3,(P-x-d)/3,d)&(Q+x,2Q-x,Q+d)\\[2pt]
 P\equiv1,\ Q\ge3&
 ((P+x-2d)/3,(P-2x-2d)/3,d)&(2Q+x,Q-x,2Q+d)
\end{array}
\]
All $x_i+d_i\equiv2\pmod3$. The four listed points give
nonnegative entries at the minimal parameters $(2,1)$ and $(4,3)$,
respectively, and each entry is nondecreasing in its parameter.
In either row the first two entries of $A_{i:}$ differ by $x_i$,
the last is $d_i$, and the coefficient of $Q$ in the product is $P$.
Thus $AB=X_N$.

For $Q=1$, $P\equiv1$, use
\[
 A=\bvec{0&1&2\\2&0&1\\1&1&1\\2&1&0},\qquad
 B=\frac13\left(NJ+\bvec{-4&2&-1&2\\8&-4&8&8\\2&-1&-1&-4}\right).
\]
Here $N\ge4$ and all entries of the correction matrix are $-1$
modulo three. Its product on the left by $A$ is $3YY\tr$, and the
row sums of $A$ are three. This covers the last case.

\emph{Obstruction.} Let $N=3^k$, $k\ge1$, and suppose $X_N=AB$
has width three. Write $A_i$ for its left rows and $B_j$ for its
right columns. The factors have full rank and are affine functions
of the labels, since the column and row spaces are those given by
$[\1\ Y]$. Write
\[
 A_1+2A_2=g t\tr,\quad B_1+2B_2=f s,\qquad
 As=p\1,\quad t\tr B=q\1\tr,
\]
where $t,s$ are primitive nonnegative integral columns. The last
two identities follow by averaging at zero, with $p=3N/f$ and
$q=3N/g$ positive integers. For $h=t\tr s$ this gives
$gh=3p$, $fh=3q$ and $pq=hN$.
In particular $h$ is a positive power of three or one.

If $3\mid h$, the two integers $p,q$ cannot both be divisible by three. Indeed modulo three
$X_N\equiv YY\tr$ has rank at most two, and rows one and three of
$Y$ form a matrix $M$ with $\det M=2$, so the corresponding principal
minor $(\det M)^2$ is nonzero. If both vanished,
$As=0$, $t\tr B=0$, and both factors would have rank two.
The image of $B$ would then be $t^\perp$,
contain the nonzero vector $s$, and lose a dimension under $A$.
This is impossible. In particular $9\nmid h$, since $9\mid h$
forces $3\mid p,q$.

If $t_j=0$, the corresponding column of $A$ vanishes at the
first two points. Affineness forces it to be a positive integral
multiple of $d$, since $d_3=1$. The same applies to a zero of $s$
and a row of $B$. Each direction has at most one zero by independence.
The two zeros cannot occur together. Indeed put $Z=[\1\ Y]$,
$A=ZL$, $B=RZ\tr$, so $LR=\operatorname{diag}(N,1,1)$.
The corresponding entry of $R(LR)^{-1}L=I$ would be the product of
the two positive multipliers. Hence their indices would coincide and
both multipliers would be one. Deleting that coordinate would give
width two for $NJ+xx\tr$.

To exclude this last possibility, its factors would be
$\1 a\tr+xu\tr$ and $b\1\tr+v x\tr$ by their spaces.
Evaluation at $x=0,1$ makes the coefficients integral. The entries
of $a,b$ are strictly positive, since $0$ is interior to the range of
$x$ and no affine component is identically zero. Comparing coefficients
gives $u\tr b=a\tr v=0$ and $u\tr v=1$. Both $u,v$ have opposite
nonzero signs in their two coordinates. Their dot product, if positive,
is at least two.

It follows that $h\ge2$, hence $h=3$. Thus at least one of $p,q$
equals one, since both are powers of three. If $s,t$ are positive,
this forces four distinct rows or columns to be coordinate vectors
of length three, impossible. Otherwise transpose to put the zero in
$t$, at position $j$, so $s>0$. Say $A_{:j}=c d$. The average
$\bar B=(B_1+2B_2)/3=(q/3)s$ satisfies
$A(B_4-\bar B)=2d$, so $B_4-\bar B=(2/c)e_j$. Thus
$3\mid q s_i$ for $i\ne j$. If $3\nmid q$, both positive $s_i$
off $j$ would be at least three, contrary to $h=3$. Hence $3\mid q$,
so $p=1$, again impossible since $s>0$. The four rows are distinct
because the labels are distinct and $Z$ has full column rank.

The count follows directly. Infinitely many powers with unbounded
successive gaps preclude eventual periodicity. Minimality follows from
\cite[Theorem 11.1]{I}.
\end{proof}

\begin{remark}
The positivity qualification in the unit-row argument matters.
For the four rows $(3,0),(3,1),(-2,0),(-2,1)$ of $Y$,
write $x,d$ for its columns. Then
\[
 NJ+YY\tr=
 \bvec{1&0&0\\1&0&1\\0&1&0\\0&1&1}
 \bvec{N\1\tr+3x\tr\\ N\1\tr-2x\tr\\ d\tr}
 \qquad(N\ge6).
\]
The left factor sends $(1,1,0)\tr$ to $\1$ but has four distinct
rows. In particular this rectangle gives no obstruction at powers
of five.
\end{remark}

\section{A simplex and one additional point}\label{sec:face}
We collect the notation shared by the constructions and the tests.
The counting convention at the end of this section connects them
to the growth results of the companion paper.

\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.253\linewidth}p{.688\linewidth}@{}}
\toprule
Symbol & Meaning in Sections~\ref{sec:face}--\ref{sec:ternary}\\
\midrule
$m,\ n=m-1$ & Number of facet points and their coordinate dimension.\\
$r=m+1$ & Ordinary rank. The matrix has order $r+1=m+2$.\\
$N=N_0+c$ & Matrix parameter. The shift is $c$.\\
$U,\ *$ & Last base label and appended label.\\
$G,\sigma, F$ & Unimodular form on the facet, height sign and full form.\\
$\lambda, T$ & Affine coefficients of the appended point and the matrix adjoining its row.\\
$H_N, X_N$ & Base matrix and full matrix $T H_N T\tr$.\\
$\gamma,\rho,\delta_N$ & $G^{-1}\1$, $\1\tr\gamma+\sigma$ and $\gcd(m,1+\rho N)$.\\
$s,t,p,q,h$ & Primitive directions, their constant values in the two factors and the pairing $h=t\tr s$.\\
$R_m(N)$ & Largest divisor of $N$ coprime to $m$. It is one on supported integers.\\
$D_m(x),E(x),B_m$ & Leading term for the supported count, exceptional count and its multiplier when defined.\\
$Z_0, M, \xi$ & Full power of a chosen prime $z$ in $m$, complementary modulus $m/Z_0$ and a representative of $N$ modulo the indicated modulus.\\
\bottomrule
\end{tabular}
\end{center}
\smallskip

Fix $m\ge4$, $n=m-1$ and $r=m+1$. Let $G$ be a symmetric integral
unimodular matrix of size $n$, $\sigma\in\{-1,1\}$ and
$F=\operatorname{diag}(G,\sigma)$. Take the $r$ base points
\[
 v_i=(e_i,0)\ (1\le i\le n),\qquad v_m=(-\1,0),\qquad v_U=(0,1).
\]
We regard them as columns, with $U$ the last base label.
Let $V$ have rows $v_i\tr$. Append a point $v_*=(y_*,d_*)\ne v_U$
with integral entries, $d_*\ge1$ and
$\1\tr y_*+d_*\equiv1\pmod m$. Its affine coefficients
$\lambda=(c_1,\ldots,c_m,d_*)\tr$ are integral, since
\[
 c_m=(1-d_*-\1\tr y_*)/m,\quad c_i=(y_*)_i+c_m\quad(i<m).
\]
Conversely every such integral column of sum one and last entry
at least one, other than the unit column at $U$, gives an admissible
point. Write
\begin{equation}\label{eq:general}
 T=\binom{I_r}{\lambda\tr},\qquad H_N=NJ+VFV\tr,\qquad
 X_N=T H_N T\tr=NJ+W.
\end{equation}
Use $v_i=(y_i,d_i)$ for all labels. Set
$\gamma=G^{-1}\1$, $\rho=\1\tr\gamma+\sigma$ and
$\delta_N=\gcd(m,1+\rho N)$. We consider $N>0$ and make assertions
about $\rk X_N$ only in the nonnegative domain.
The first $m$ points, called the facet points, have average zero.
The matrix $[\1\ V]$ has absolute determinant $m$, by subtracting
row $U$ from the others and adding the first $n$ differences to the
last. Thus $H_N$ is invertible and $X_N$ has rank $r$.

\begin{lemma}[Restrictions on a product]\label{lem:base}
For any width-$r$ product $X_N=AB$ over $\N$ there are primitive
$s,t\in\N^r$ with $As=p\1$, $t\tr B=q\1\tr$, $h=t\tr s$ and
\begin{equation}\label{eq:packet}
 pq=hN,\qquad m\le h,\qquad p,q\mid mN,\qquad
 \gcd(p,q,h)\mid1+\rho N,\qquad h\mid m\delta_N .
\end{equation}
The two directions together have at most one zero coordinate.
If $t_j=0$, then $A_{:j}=c d$ for an integer $c>0$, with $d$ the
height column, and
\begin{equation}\label{eq:atU}
 B_{:U}=(N/p)s+(\sigma/c)e_j .
\end{equation}
The transposed assertion holds when $s_j=0$.
If $\delta_N=1$, then after transposing and permuting inner coordinates
we have
\begin{equation}\label{eq:normal}
 h=m,\quad t=(\1_m,0)\tr,\quad s=(\1_m,b)\tr,\quad b>0,\quad
 p\mid N,\quad p>1,\quad (p,m)=1,\quad q=mN/p ,
\end{equation}
using block notation for the two columns. In particular every supported
$N$ with $\delta_N=1$ is exceptional.
\end{lemma}
\begin{proof}
Put $Z=T[\1\ V]$. The full-rank spaces give
\[
 A=ZL,\qquad B=RZ\tr,\qquad LR=\operatorname{diag}(N,F)=D_N
\]
with invertible rational $L,R$. The first row of $L$ and first
column of $R$ are averages over the facet rows and columns of the
factors. They are nonnegative and pair to $N>0$. Let $t\tr$ and
$s$ be their respective primitive integral directions. Put
\[
        h=t\tr s,\qquad p=L_{1:}s,\qquad q=t\tr R_{:1}.
\]
Then $h>0$, $L_{1:}=(p/h)t\tr$ and $R_{:1}=(q/h)s$, so $pq=hN$.
The other rows of $L$ annihilate $s$ and the other columns of $R$
are annihilated by $t\tr$. Hence $As=p\1$ and $t\tr B=q\1\tr$,
which show that $p,q$ are positive integers.

Subtract the row at $U$ from the facet rows of $A$, and the column
at $U$ from the facet columns of $B$. The resulting matrices multiply
to a matrix of absolute determinant $m^2$ by the difference determinant
above and unimodularity of $F$. The vectors of signed maximal minors
of the first matrix and of the transpose of the second are integral
multiples of $s$ and $t$, by primitivity. Cauchy--Binet therefore
gives $h\mid m^2$.

Choose integral $u,v$ with $u\tr s=t\tr v=1$. Write
\[
 u\tr L^{-1}=(1/p,z\tr),\qquad R^{-1}v=(1/q,{z'}\tr)\tr .
\]
The initial entries follow from $Ls=pe_1$ and $t\tr R=qe_1\tr$.
Evaluating $u\tr B$ and $Av$ at the coordinate units gives
$Fz=\eta-(N/p)\1$ and $Fz'=\eta'-(N/q)\1$ with integral $\eta,\eta'$.
Evaluation at $(-\1,0)$ gives $p,q\mid mN$, or $h\mid mq,mp$.
Now
\[
 u\tr v=1/h+(\eta-(N/p)\1)\tr F^{-1}(\eta'-(N/q)\1).
\]
Multiply by $h$ and use $pq=hN$ to get
$\gcd(p,q,h)\mid 1+\rho N$. At any prime the excess valuation of
$h$ over $m$, if positive, is bounded by the valuations of $m,p,q,h$
because $h\mid m^2,mp,mq$. Hence $h\mid m\delta_N$.

If $t_j=0$, the corresponding column of $A$ vanishes on the facet.
Affineness and independence make it a positive multiple $c d$, with
$c$ integral by evaluation at $U$. Since
$A(B_{:U}-(N/p)s)=\sigma d$, injectivity gives~\eqref{eq:atU}.
Independence allows at most one zero per direction. If both directions
had a zero, the corresponding entry of $R D_N^{-1}L=I$ would be
$\sigma$ times the product of the two positive multipliers. This
forces the positive sign, equal indices and both multipliers one.
Deleting this coordinate leaves a width-$m$ product for
$(N+y_i\tr G y_j)_{ij}$. Its two factors have the form
$[\1\ Y]L'$ and $R'[\1\ Y]\tr$ with $Y$ the horizontal coordinates
and $L'R'=\operatorname{diag}(N,G)$. The matrices $L',R'$ are integral
by evaluation at zero and the units. Their constant row and column
are strictly positive since zero is interior to the horizontal simplex.
Thus the two primitive directions have pairing at least $m$. Yet the
same maximal-minor argument at zero and the units makes this pairing
divide $|\det G|=1$, a contradiction.

Consequently $h\ge m$. When $\delta_N=1$, equality holds, with exactly
one zero and every other coordinate product one. Orient as
in~\eqref{eq:normal}. Now~\eqref{eq:atU} gives $p\mid N$ and hence
$m\mid q$. The gcd condition forces $(p,m)=1$. If $p=1$, positivity
of $s$ forces $r+1$ distinct rows of $A$ to be coordinate rows of
length $r$. The rows are distinct since the points are distinct and
$D_N Z\tr$ has full row rank. This proves the lemma.
\end{proof}

\begin{proposition}[Structure at a zero]\label{prop:defect}
Suppose $t_j=0$ in Lemma~\ref{lem:base}. Move $j$ to the last
position and write $A_{:j}=c d$. Then
\[
 \frac{p}{\gcd(p,N)}=c,\qquad c\mid\delta_N,\qquad
 h=mc,\qquad t=\binom{\1_m}{0},\qquad
 s=\binom{c\1_m}{b},\quad b>0,\quad (b,c)=1 .
\]
In fact $p=cP$, $q=mQ$, where $PQ=N$, $P>1$, $(P,m)=1$.
Consequently both directions are strictly positive in every
width-$r$ product at a supported $N$. For each $m\ge4$, every
divisor $c$ of $m$ occurs for infinitely many $N$ with a fixed
integral Gram perturbation.
\end{proposition}
\begin{proof}
The least common denominator of $(N/p)s$ is $p/\gcd(p,N)$ by
primitivity. By~\eqref{eq:atU} it is also the denominator of
$\sigma/c$, namely $c$. Thus $c\mid m$ since $p\mid mN$.
Write $p=cP$, $N=PQ$ with $(Q,c)=1$. Off the last position,
integrality in~\eqref{eq:atU} gives $s=(cu,b)$ in block notation
with $u\in\Z_{>0}^m$, $b>0$ and $(b,c)=1$.
Write $A_U=(x,c)$. Then $P=xu+b$ by $A_Us=p$.

Let $R$ be the first $m$ rows and columns of $A$, and $E$ the
matrix of horizontal facet rows. The leading base block of $A$
is invertible and has last column $c e_U$, so $R$ is invertible.
We have $Ru=P\1$. Thus any common divisor of the entries of $u$
divides $P$ and hence $b$, so $u$ is primitive and $P\mid\det R$.
Subtract column $U$ of $B$ from its first $m-1$ columns and retain
the first $m$ rows, obtaining an integral matrix $L$. Then
\[
             R[\,u\ L\,]=[\,P\1\ EG\,],\qquad
             |\det R|\,|\det[\,u\ L\,]|=Pm.
\]
Write $t=(t',0)$ in blocks. The relation $(t')\tr L=0$ and
primitivity make the signed maximal minors of $L$ a nonzero
integral multiple of $t'$. Consequently
\[
       m\le (t')\tr u\le |\det[\,u\ L\,]|\le m .
\]
All coordinates of $t'$ and $u$ are therefore one. This gives
$h=mc$ and $q=mQ$. Now $c\mid\gcd(p,q,h)$ since $c\mid m$.
By~\eqref{eq:packet}, $c\mid\delta_N$. Also $\gcd(P,m)$ divides
both $N$ and $1+\rho N$, so $(P,m)=1$.

If $P=1$, then $P=xu+b$ forces $x=0$ and $b=1$. Row $U$ of $X_N$ would be divisible
by $c$, forcing $c=1$ from the entries $N,N+\sigma$. This gives
$p=1$, impossible by the distinct-row argument since $s>0$.
Thus $P>1$. A supported $N$ has no such divisor. Transposing
rules out a zero in the other direction as well.

Take $\sigma=1$, $D=I_n+e_1e_n\tr$, $G=D\tr D$ and
$v_*=(e_1-e_2,1)$. Let $Y$ contain all horizontal rows, $E$ its first
$m$ rows and $d$ the height column. Put $R=J_m-I_m$ and
$x=(\1_{m-2}\tr,0,0)$. For any $Q\ge m+2$ with $c\mid Q+1$, take
$N=(m-1)Q$ and
\[
 A=\left[\begin{array}{c|c}
 R & \mathbf 0_m\\ x & c\\ x+R_1-R_2 & c
 \end{array}\right],
 \qquad B=\bvec{QJ-EGY\tr\\
  (Q\1\tr+d\tr+\1\tr Y\tr)/c}.
\]
The numerator in the last row is $Q+1$ modulo $m$.
The entries of $EGY\tr$ have absolute value at most
$\1\tr G\1=m+2$ because $G$ is entrywise nonnegative. Thus both
factors are integral and nonnegative. The identities $RE=-E$ and
$xEG=\1\tr$ give $AB=NJ+YGY\tr+dd\tr$. With
$s=(c\1_m\tr,1)\tr$, $t=(\1_m\tr,0)\tr$ the parameters are
$p=c(m-1)$, $q=mQ$ and $h=mc$. In particular $(m,c,Q)=(4,2,7)$
gives a positive matrix of order six with $p=6$ and $N=21$.
\end{proof}

In particular $p\mid N$ at a zero of $t$ holds exactly when
$c=1$, equivalently $h=m$. The example above shows why the pairing
hypothesis matters. The strict positivity on supported inputs will
also remove a potential unbounded column in Section~\ref{sec:rays}.

\subsection*{Realizing the weights}
We record two constructions for use below. For any $\gamma$ with
$\gamma_1=1$, put $D=\1\tr\gamma$, $V_0=[\gamma,e_2,\ldots,e_n]$ and
\[
 D_0=\bvec{D&\1\tr\\\1&\operatorname{diag}(0,1,\ldots,1)},\qquad
 G=V_0^{-\mathsf T}D_0V_0^{-1}.
\]
Expansion in the second row gives $\det D_0=-1$ and the first column
gives $G\gamma=\1$. For a Gram form suppose instead that $\gamma$ is
primitive and $v\in\Z^n$ is primitive of squared length $D$. There
exists a unimodular $U_0$ with $U_0\gamma=v$ and $U_0\tr v=\1$.
Indeed any pair of a primitive functional and primitive vector of
pairing $D$ can be put in the same normal form in dimension at least
three. Put the functional first, reduce the vector to $(D,g,0,\ldots,0)$
by operations on the tail, and use $\gcd(D,g)=1$ to make the third
coordinate one by additions. Clear the second and interchange the
two tail coordinates. Apply this to $(\1\tr,\gamma)$ and $(v\tr,v)$.
Then $G=U_0\tr U_0$ gives $G\gamma=\1$.

For the original weights $w=(1,2,\ldots,m-1)\tr$ use
$v=(k,k-1,1,\ldots,1)$ with $k-1$ ones when $m=2k$, or
$v=(k,k,1,\ldots,1)$ with $k$ ones when $m=2k+1$. Pad with zeros
to length $m-1$. These have squared length $m(m-1)/2$.

\subsection*{Counting convention}
The following normalization is used in Propositions~\ref{prop:f15}
and~\ref{prop:odd} and in Theorem~\ref{thm:exact}.
For $j$ distinct prime divisors of $m$ set
\[
 D_m(x)=\frac{(\log x)^j}{j!\prod_{\ell\mid m,\ \ell\ {\rm prime}}\log\ell}.
\]
The supported integers through $x$ number
$D_m(x)+O_m((1+\log x)^{j-1})$. Indeed the nonnegative exponent tuples
lie in a simplex. The union of their unit cubes contains it and is
contained in the simplex with $\log x$ increased by the sum of the
prime logarithms. A fixed coprime cofactor and the requirement that
all exponents be positive each change the count only by the error term.
Write $E(x)$ for the number of exceptional parameters through $x$ and
$B_m$ for the leading multiplier when $E(x)\sim B_m D_m(x)$.
A fixed translation to shifts does not affect this estimate.
For the original configuration
\begin{equation}\label{eq:points}
           v_*=(e_1,m),\qquad \gamma=w ,
\end{equation}
the companion results~\cite[Theorem 13.1 and Corollary 13.3]{I}
give, for the original negative and Gram constructions,
\[
 E(x)=B_m D_m(x)+O_m((1+\log x)^{j-1})
\]
with an effectively specified positive integer $B_m$ for each
construction and fixed positive start. Proposition~\ref{prop:f15}
uses this existence assertion to bound the multiplier from below.

\section{The last point at height one}\label{sec:oneheight}
We first isolate a cost of the height-$m$ point in~\eqref{eq:points}.
The sign of the last term in the form is immaterial for this cost.

\begin{proposition}[Height cost]\label{prop:f15}
For~\eqref{eq:points} and either sign, if $\delta_N=1$, every
width-$r$ product oriented as in~\eqref{eq:normal} has $p\ge bm\ge m$.
In particular $B_m\ge\varphi(m)$.
\end{proposition}
\begin{proof}
The last column of $A$ is a positive integral multiple $c d$.
Its last entry is $cm$. Hence $A_*s=p\ge bcm$.
For $N=e\prod_{\ell\mid m,\ \ell\ {\rm prime}}\ell^{i_\ell}$ with
each $i_\ell>0$ and $(e,m)=1$, we have $\delta_N=1$ and $p\mid e$.
Thus every $e<m$ coprime to $m$ contributes a full leading term.
\end{proof}

For the rest of this section fix distinct $a,b\in\{1,\ldots,n\}$.
We lower the last point and take the following configuration in the
order $1,\ldots,m,U,*$.
\begin{equation}\label{eq:short}
 (e_1,0),\ldots,(e_n,0),\quad(-\1,0),\quad(0,1),\quad(e_a-e_b,1).
\end{equation}
Write $Y$ for the matrix with rows $y_i\tr$ alone and $d$ for the column of heights. Define
\begin{equation}\label{eq:shortX}
 W=YGY\tr+\sigma dd\tr,\quad X_N=NJ+W,\quad
 \gamma=G^{-1}\1,\quad \rho=\1\tr\gamma+\sigma,\quad H=\max_i\|Gy_i\|_1 .
\end{equation}
Here $N>0$ and we speak of integer rank only for nonnegative $X_N$.
Put $\delta_N=\gcd(m,1+\rho N)$.

In particular, by Lemma~\ref{lem:base}, a supported $N$ with
$\delta_N=1$ has the larger rank. We must construct width-$r$
products for the inputs with a coprime factor greater than one.

\subsection*{Two explicit products}
We first give a construction that allows $p$ to be small.
\begin{lemma}[Circulant product]\label{lem:circ}
For every $N=pQ$, $p>1$, $(p,m)=1$, there is a width-$r$ product when
$Q\ge Q_0$ for an effective $Q_0$ independent of $p$.
\end{lemma}
\begin{proof}
Here index the $m$ unit vectors $f_0,\ldots,f_{m-1}$ cyclically from
zero. Make a circulant with rows $\sum_{j=0}^{p-1}f_{i+j}\tr$,
counting multiplicities. Its row and column sums are $p$. Its determinant
is $p$, since for a primitive $m$th root $\omega$ the nonconstant
Fourier eigenvalues have product
$\prod_{k=1}^{m-1}(\omega^{kp}-1)/(\omega^k-1)=1$.
Indeed the geometric vectors with entries $\omega^{ki}$ diagonalize
the cyclic shift and multiplication by $p$ permutes the nonzero residues.

Assign rows zero and one to $a,b$, respectively, then assign the others
in increasing order of the remaining labels. Call the reordered rows
$R_i$. For $u=p\bmod m$, $R_a-R_b=f_0\tr-f_u\tr$. Replacing the last
row $R_m$ by $\1\tr$ divides the determinant by $p$, since the sum of all
rows is $p\1\tr$. Hence there is an integral $m\times n$ matrix $E$ with
\[
 R_i E=e_i\tr G\quad(1\le i\le n),\qquad \1\tr E=0.
\]
Then $R_m E=-\1\tr G$, and $E$ depends only on $u$ because increasing
$p$ by $m$ adds $\1\tr$ to every $R_i$. Use
\begin{gather*}
 A_{i:}=(R_i,0)\ (i\le m),\qquad A_{U:}=(f_u\tr,1),\quad A_{*:}=(f_0\tr,1),\\
 B_{:j}=\binom{Q\1+Ey_j}{(p-1)Q-f_u\tr Ey_j+\sigma d_j}.
\end{gather*}
The face rows give $N+y_i\tr Gy_j$, row $U$ gives $N+\sigma d_j$ and
the last row adds $(R_a-R_b)Ey_j$ to row $U$. Nonnegativity holds
uniformly by taking $Q_0$ to be the largest, over unit residues $u$,
of the least positive $Q$ making the displayed column nonnegative
for all $j$ at the smallest $p>1$ in that residue.
\end{proof}

For the other product index $f_1,\ldots,f_m$ from one. Write
$\mathcal L_m=\{z\in\Z^m:\1\tr z=0\}$.
\begin{lemma}[Large divisor]\label{lem:big}
Suppose for each unit $P\bmod m$ the columns of an integral matrix
$E$ form a basis of $\mathcal L_m$, and
\[
      E(P\gamma)\equiv\1\pmod m,\qquad E y_i\ge-\1\quad\text{for all }i .
\]
Let $L$ bound the coordinate range of a solution of $E\tr x=Gy_i$,
over all labels and all chosen bases. Then $N=PQ$ has width $r$ whenever
$(P,m)=1$, $P\ge m(1+L)$ and $Q\ge1$.
\end{lemma}
\begin{proof}
Let $\tau$ be the representative of $P$ in $[1,m-1]$. Set
\begin{equation}\label{eq:largex}
 A_{i:}=(x_i\tr,d_i),\quad E\tr x_i=Gy_i,\quad\1\tr x_i=P-\tau d_i,
 \qquad B_{:j}=\binom{Q\1+Ey_j}{\tau Q+\sigma d_j}.
\end{equation}
An integral solution of the difference equations exists because
the columns of $E$ together with $f_m$ form an integral basis of
$\Z^m$. It is unique up to an integer constant. Its sum is congruent to
$P\gamma\tr Gy_i=P\1\tr y_i\equiv P-\tau d_i\bmod m$, so the
constant can be chosen as required. Since $d_i\in\{0,1\}$ and
$\tau\le m-1$, the mean $(P-\tau d_i)/m$ is at least $L+1/m$.
The coordinate range is at most $L$, so even the least entry is positive.
Both factors are nonnegative and multiplication gives~\eqref{eq:shortX}.
\end{proof}

In particular, setting $P=R_m(N)$ uses one of the two products at every
nonsupported $N\ge m(1+L)Q_0$. Every $N$ divisible by all primes of
$m$ has $\delta_N=1$. Consequently these bases give $B_m=1$ by the
same simplex count as before. This argument is independent of the sign.

\begin{proposition}[A path basis for both parities]\label{prop:odd}
Take $\gamma=(1,\ldots,m-1)\tr$, $a=1$, $b=3$. The two products
give $B_m=1$ for every $m\ge4$.
\end{proposition}
\begin{proof}
Write $D_s=f_s-f_{s+1}$, $\pi(i)=Pi\bmod m$ in $[1,m-1]$.
The columns $E_i=D_{\pi(i)}$ form a basis, and
$\sum sD_s\equiv\1\bmod m$. The only possible violation is a $-2$
in $E_1-E_3$, when $\pi(3)=\pi(1)+1$. This requires $2P\equiv1$,
impossible for even $m$, by parity. For other pairs of
distinct labels the obstruction for the unmodified path would be
$P(b-a)\equiv1\pmod m$. The repair below is for $(1,3)$.

For odd $m$ in that residue, let $u=(m+1)/2$, $v=u+1$. Then
$\pi(1)=u$, $\pi(3)=v$. Change the columns in slots $u,1,u-1$,
where the slot is the value of $\pi$, by adding respectively
$D_v,-D_v,-D_v$. The four slots are distinct. The operations preserve
the basis and the weighted sum because $u-1-(u-1)=0$.
Now $E_1-E_3=D_u$, and $E(-\1)=f_m-f_1+D_v$.
The two columns from which $D_v$ is subtracted are in slots strictly
below $v-1$. All required entries are at least $-1$. Recovering the
ordinary path differences changes at most three entries of the permuted
$Gy_i$ by one copy each of a single entry. Hence the sum of absolute
differences is at most $4H$, which bounds the range.
\end{proof}

\subsection*{The two order-eight examples}
\begin{theorem}[Two order-eight perturbations]\label{thm:fable}
Use $m=6$, $a=1$, $b=4$ and take respectively
\[
 G_-=\bvec{31&1&-3&-4&0\\1&0&0&0&0\\-3&0&1&0&0\\-4&0&0&1&0\\0&0&0&0&1},
 \qquad G_+=U_+\tr U_+,\quad
 U_+=\bvec{0&1&0&0&0\\1&-3&1&1&1\\-2&-1&1&2&2\\-2&1&0&1&1\\-1&-2&1&1&2}.
\]
With matching height sign, $X_N$ is positive from $N=29,16$ respectively.
The ordinary rank is seven. Each $N=2^i3^j$ in the positive domain has integer
rank eight, and these are all such inputs from $9450,5376$ respectively.
\end{theorem}
\begin{proof}
Direct multiplication gives minimum entries of $W$ equal to $-28,-15$,
absolute determinants of $G_\pm$ equal to one, and weights
\[
 \gamma_-=(1,2,4,5,1)\tr,\quad\gamma_+=(5,4,2,1,5)\tr .
\]
Thus $\rho=12,18$ and Lemma~\ref{lem:base} applies at every $N$.
For sign minus and $P\equiv1$ take
$E=[D_1,D_2,D_3,D_4,f_6-f_3]$.
Negate it for sign plus and again for $P\equiv5$. These are tree bases
since a leaf coordinate can be removed successively using its sole
incident edge. Directly $E(P\gamma)\equiv\1$ and all $Ey_i\ge-\1$.
The range is at most $H$ by summing differences along a tree path.
For clarity the numerical bounds from the displayed matrices are
\[
\begin{array}{c|cc|cc}
 &H&6(1+H)&p=5&p=7\\\hline
 - &44&270&(35,25)&(28,3)\\
 + &55&336&(16,7)&(15,8)
\end{array}
\]
The last two columns give the pairs
\[
 \left(\max_{i,j}[-(Ey_j)_i],\ \max_j(f_u\tr Ey_j-\sigma d_j)\right)
\]
for the circulant of Lemma~\ref{lem:circ} in its specified row order.
Thus $Q_0=35,16$ suffice, giving the
stated products of bounds. Section~\ref{sec:finite} treats the prefix.
\end{proof}

\section{Exact support at the symmetric minimum}\label{sec:path}
\subsection*{Why balanced trees stop working}
Orient a tree edge from tail to head and use the column
$f_{\rm head}-f_{\rm tail}$. Its head size is the number of vertices in
the component of the head after cutting the edge. For this tree basis the
congruence in Lemma~\ref{lem:big} holds exactly when each head size is
congruent to $P\gamma_i$. Indeed summing coordinates on that component
leaves just the coefficient of the cut edge. Conversely the difference
from $\1$ then has zero sum on every such component and on the whole tree
modulo $m$. Removing leaves gives the result. For the point $-\1$, the requirement $E(-\1)\ge-\1$ is exactly
$\deg_{\rm out}-\deg_{\rm in}\ge-1$ at every vertex. Call this
one-sided balance. Reversing all arrows preserves two-sided balance,
but the one-sided condition alone is necessary here.

\begin{proposition}\label{prop:tree}
Let $m=2k$ and suppose some unit $u$ lies in $(m/3,m/2)$. If one-sidedly balanced
oriented trees realize the prescribed head sizes $P\gamma_i\bmod m$
for every unit $P$, then $\sum\gamma_i\equiv k\bmod m$. In particular,
no such family at $m=30$ can realize a weight sum of $1\bmod30$.
\end{proposition}
\begin{proof}
Every leaf at $P$ gives a head size $\pm1\bmod m$, hence
a cut of smaller size $u$ at $uP$. Root the latter tree at a vertex
whose removal leaves no component larger than $m/2$. Find such a
vertex by moving into an oversized component while one exists. The
next oversized component is strictly smaller, since it cannot point
back. Cuts of smaller size $u$ now give disjoint rooted subtrees
of size $u$. There are at most two since $3u>m$. Thus every tree
is a path.

One-sided balance forbids
an internal sink. A path is therefore directed throughout or has
one internal source. In the second case, if the shorter arm has
length $a\ge1$, the head sizes occurring twice are exactly
$1,\ldots,a$, with $a\le k-1$. Multiplication by $u$ must map
this set to itself, since it preserves multiplicities and the
number of doubled classes. This fails for $a=1$ since $u\ne1$.
For $a\ge2$ the representative $2u$ lies between $2m/3$ and $m$,
also impossible. Thus the path is directed and its head sizes
$1,\ldots,m-1$ sum to $k\bmod m$. At $m=30$ take $u=13$.
\end{proof}

Without balance the literal head-size question has a positive answer.
At $m=30$ reverse just the edge of size $7$ on a directed path, changing
the sum by $16$. For each $P$ reverse the edge of size $7P\bmod30$ and
relabel the path by multiplication by $P$. This does not supply the
balanced bases used for the first order-eight example. For primorials $m\ge30$ the proposition
always applies, since $k$ is odd and $k-2$ is a unit in the indicated
interval.

\subsection*{A single column addition}
\begin{theorem}[Exact prescribed support]\label{thm:exact}
For every $m\ge4$ there are explicit instances of~\eqref{eq:shortX},
one with negative sign and one with an integral Gram perturbation, satisfying
\[
 \rk X_N=
 \begin{cases}
 m+2& R_m(N)=1,\\
 m+1& R_m(N)>1
 \end{cases}
 \qquad\text{for all sufficiently large }N .
\]
Every supported $N>1$ in the nonnegative domain already has the higher
rank. If $m$ is composite the examples can have $m\mid\rho$.
For $m=m_j$, $j\ge2$, these orders attain the minimum in~\cite[Theorem 11.1]{I} and
\[
 E(x)=\frac{(\log x)^j}{j!\prod_{\ell\mid m,\ \ell\ {\rm prime}}\log\ell}
       +O_m((1+\log x)^{j-1}).
\]
For $m_1=2$, the analogous order-four example is
given in~\cite[Corollary 13.3]{I}.
\end{theorem}
\begin{proof}
For the composite choices below, $m\mid\rho$ implies
$\delta_1=1$. Hence the same higher-rank conclusion includes $N=1$
whenever it belongs to the nonnegative domain.
Write $w=(1,\ldots,m-1)\tr$. For an odd prime $m\ge5$ use
Proposition~\ref{prop:odd}. Every supported $N>1$ is divisible by $m$
itself, and the two choices of $G$ are supplied by Section~\ref{sec:face}.
For even $m=2k$ put
\[
 b=k,\qquad a=k+\sigma,\qquad
 \gamma_i=i\ (i\ne b),\qquad
 \gamma_b=\begin{cases}
 1 &\sigma=-1,\\
 m-1&\sigma=1,\ m\ge6,\\
 -1&\sigma=1,\ m=4 .
 \end{cases}
\]
For odd composite $m=2k+1$ choose $b$ a proper divisor strictly between
$1$ and $m$, put $a=1$ for $\sigma=1$ and $a=m-1$ for $\sigma=-1$,
and take $\gamma=w-a e_b$. Both definitions have
\[
  \gamma_b\equiv b-a\bmod m,\qquad
  \1\tr\gamma+\sigma\equiv0\bmod m .
\]
The key choice is that $b$ is a nonunit. For each unit $P$ take the
permuted path of Proposition~\ref{prop:odd} and set
\begin{equation}\label{eq:change}
      E_i=D_{\pi(i)}\quad(i\ne a),\qquad
      E_a=D_{\pi(a)}+D_{\pi(b)} .
\end{equation}
This preserves the basis. The coefficient of $D_{\pi(b)}$ in $E(P\gamma)$
is $P(\gamma_a+\gamma_b)\equiv Pb$, so the weighted sum is unchanged
modulo $m$. Each single column is at least $-\1$ and
$E(e_a-e_b)=D_{\pi(a)}$. Finally $E(-\1)=f_m-f_1-D_{\pi(b)}$
is at least $-\1$ because $\pi(b)\ne1$. The original path differences
are recovered by one subtraction, so their absolute sum is at most
$2H$. Lemmas~\ref{lem:base}, \ref{lem:circ} and~\ref{lem:big}
give the assertion with $L=2H$.

It remains to realize the weights. For the negative sign replace $w$
by $\gamma$ and the top left entry of $D_0$ by $\sum\gamma_i$ in the
construction preceding~\eqref{eq:points}. Since $\gamma_1=1$,
the same determinant proof gives a symmetric integral unimodular
$G$ with $G\gamma=\1$. For the positive sign use the primitive pair
argument in Section~\ref{sec:face}. The required primitive vector $v$
of squared length $\sum\gamma_i$ is given below, padding by zeros to
length $m-1$.
\[
\begin{array}{c|c|c}
 m&v\text{ before padding}&\sum\gamma_i\\\hline
 4&(1,1,1)&3\\
 2k,\ k\ge3&(k,k-1,2,\underbrace{1,\ldots,1}_{2k-6})&2k^2-1\\
 2k+1\text{ composite}&(k,k,\underbrace{1,\ldots,1}_{k-1})&2k^2+k-1
\end{array}
\]
The vector in the even row is primitive also at $k=3$ since consecutive
integers occur. The map $U$ with $U\gamma=v$ and $U\tr v=\1$ gives
$G=U\tr U$ and Gram rows $((Uy_i)\tr,d_i)$. The same construction of
$G$ for odd primes uses the original weights and norm in
Section~\ref{sec:face}.

One may start at
$N_0=\max(2,1-\min_{i,j}W_{ij},\,m(1+L)Q_0)$ and take $M=X_{N_0}$.
The equivalence then holds for \emph{every} shift $c\ge0$ at $N=N_0+c$.
Counting the exponent simplex, deleting the fixed initial segment
and translating the upper endpoint gives the displayed estimate.
Infinitely many failures of density zero preclude eventual periodicity.
\end{proof}

Return to $m=6$ from the introduction. For all sufficiently large
$N=2^i3^j$, even when one exponent is zero, $\rk X_N=8$.
Introducing the prime $5$ changes the rank to $\rk X_{5N}=7$.

\begin{example}[Order 32]\label{ex:32}
Use $m=30$, $b=15$, $a=14$ for the negative sign or $a=16$ for the Gram case.
Replace the fifteenth entry of $w$ by $1$ or $29$, respectively.
The sums become $421$ and $449$ and $\rho$ becomes $420$ and $450$.
Multiplication by any of the eight units fixes slot $15$.
The column addition~\eqref{eq:change} therefore works in every class.
For either choice the exceptional integers in the asserted range are
exactly $N=2^i3^j5^k$ with $i,j,k\ge0$. The coefficient is
$1/(6\log2\log3\log5)$.

To specify the perturbations uniquely, take the displayed $D_0$
construction of Section~\ref{sec:face} for the negative sign. For
the Gram example take $v=(15,14,2,1,\ldots,1,0,0)\tr$ with 24 ones.
Set column 15 of $U_0$ equal to $e_4$. Match the remaining column
indices from 2 to 29, omitting 15, in order with the row indices
from 1 to 29 omitting 4 and 5. For a match $(i,j)$ put
$(U_0)_{:i}=e_j+(1-v_j)e_4$. Choose column one so that
$U_0\gamma=v$. Then $U_0\tr v=\1$ and $|\det U_0|=1$, the latter
by replacing the first column by $v$ and expanding at row five.
Use $G=U_0\tr U_0$.

The two original examples start at $N_0=1\,782\,636\,975$ and
$2\,117\,791\,475$ respectively. To verify these starts, proceed as follows. For each unit $u$, solve~\eqref{eq:largex}
at $Q=1$ and the smallest $P>1$ in the class, allowing signs.
Each increase by $30$ adds one to every core entry of $A$ and leaves
$B$ unchanged. Write $P_u$ for the first such $P$ with nonnegative core
and $Q_u$ for the bound of Lemma~\ref{lem:circ} in that class.
The two constructions cover every nonsupported $N$ above
$\max_u(P_u-30)(Q_u-1)$ by taking $P=R_m(N)$. The entries, bases,
thresholds and products at these endpoints are checked by
\texttt{order32.py}. Section~\ref{sec:seed32} improves both sufficient bounds.
\end{example}

\section{Changing the height at fixed gcd}\label{sec:rescue}
\subsection*{A converse at height one}
For a prime $\ell\mid m$, the divisibility condition $\ell\mid\delta_N$
is equivalent to $\rho N\equiv-1\pmod\ell$. The next theorem shows
when these congruences decide the rank on supported integers.

\begin{theorem}\label{thm:rescue}
Use the specific last point $v_*=v_U+v_a-v_b$ of
\eqref{eq:short}--\eqref{eq:shortX}, so $A_*=A_U+A_a-A_b$ in
every width-$r$ product by its column space. All sufficiently
large $N$ with $\delta_N>1$, including nonsupported $N$, have
integer rank $r$. Consequently on
supported integers we obtain the eventual equivalence
\[
           \rk X_N=r+1\quad\Longleftrightarrow\quad\delta_N=1 .
\]
No hypothesis on bases in Lemma~\ref{lem:big} is required.
\end{theorem}
\begin{proof}
Fix a prime $\ell\mid\delta_N$ and work first in $\Z/\ell\Z$.
Both $\rho$ and $N$ are units. Use the first $r$ labels, omitting $*$.
Put $t=(\sigma\rho)^{-1}$ and choose
\[
 \beta_U=t,\qquad \beta_i=t\sigma\gamma_i+z\ (1\le i\le n),\qquad
 \beta_m=z,\qquad z\ \text{chosen so that }\beta_b=-t .
\]
The sum of the $\beta_i$ is $t(1+\sigma\1\tr\gamma)=1$, since
$\ell\mid m$. The corresponding sum of $y_i$ with these coefficients
is $t\sigma\gamma$. In column $j$ the sum is
$N+t\sigma(\1\tr y_j+d_j)\equiv N+\rho^{-1}=0\bmod\ell$,
so $\beta\tr X_{1:r,:}=0\bmod\ell$.
Here and below $1:r$ denotes all the base labels including $U$.

We build a nonnegative integral square matrix $C$ of order $r$ with
row sums $\ell$, determinant of absolute value $\ell$, and
$\beta\tr C=0\bmod\ell$. Its rows $C_i$ must in addition satisfy
$C_U+C_a-C_b\ge0$. Order the labels $i_1,\ldots,i_r$ starting with
$U,b,a$. Define
\[
 s_h=\left[\sum_{j\le h}\beta_{i_j}-1\right]_\ell,\quad 1\le h<r ,
\]
where brackets take representatives from $0$ to $\ell-1$.
Sort these numbers increasingly, breaking ties by \emph{decreasing}
$h$. Write $z_1,\ldots,z_{r-1}$ for the sorted list, $z_0=0,z_r=\ell$,
and $\pi(h)$ for the position of $s_h$. With
$D_i=f_i-f_{i+1}$ now of length $r$, take
\[
 C_{i_1}=(z_1-z_0,\ldots,z_r-z_{r-1}),\qquad
 C_{i_{h+1}}=C_{i_h}+D_{\pi(h)}\tr .
\]
Each internal coordinate is incremented and decremented once. If its
initial gap is zero the increment comes first by the tie convention.
The first coordinate can only increase and the last starts at least
one. Thus all rows are nonnegative. Taking successive differences gives
a basis of the sum-zero lattice together with a row of sum $\ell$,
so $|\det C|=\ell$. Also
\[
 \beta\tr C\equiv C_{i_1}-\sum_{h<r}s_h D_{\pi(h)}\tr
             =\ell f_r\tr\equiv0\pmod\ell .
\]
Finally $s_2=\ell-1$, whereas $s_1\ne\ell-1$ since $t\ne0$.
Thus $2$ is the smallest index attaining the maximum. Decreasing
index order within the tie places it last, giving $\pi(2)=r-1$, so that $C_a-C_b=D_{r-1}\tr$.
The last coordinate of $C_U$ is one. This proves the extra inequality,
including when $\ell=2$.

Append $C_U+C_a-C_b$ to $C$ to form $A$. Set
\[
 B=C^{-1}X_{1:r,:}=(N/\ell)J+C^{-1}W_{1:r,:}.
\]
The columns of $C$ generate a lattice of index $\ell$ in $\Z^r$,
contained in the congruence kernel of $\beta\tr$. That kernel has
index $\ell$ as well since $\beta_U\ne0$. Hence $B$ is integral.
The formula for the appended row gives $AB=X_N$. Taking
$N\ge\ell\max(0,-\min(C^{-1}W_{1:r,:}))$ suffices for nonnegativity.
There are finitely many choices of $\ell$ and the data for each are
fixed. Apply Lemma~\ref{lem:base} for the opposite implication.
\end{proof}

\subsection*{A lattice for two independently growing factors}
The following construction allows two coprime parts of $m$ to be
assigned to opposite sides of a product. It will also handle the case
where a prime power can be divided between the two sides.

\begin{lemma}[Splitting the parameter]\label{lem:twofactor}
Fix the data in~\eqref{eq:general}. Write $N=N_1N_2$ with positive
integer factors. Suppose that
\[
 ab\mid m,\qquad (aN_1,b)=(a,N_2)=1,\qquad
 d\mid b,\qquad d\mid 1+\rho N,\qquad h=abd>m
\]
for positive integers $a,b,d$. If both $N_1,N_2$ are sufficiently
large, then $\rk X_N=r$. The threshold is effective and depends
only on the fixed data.
\end{lemma}
\begin{proof}
Set $A_0=aN_1$, $p=dA_0$, $q=bN_2$ and $D=(1+\rho N)/d$,
so $pq=hN$. Write $g=F^{-1}\1$.
In $\Q\times\Q^m$ take the lattice
\begin{equation}\label{eq:split}
 K=\{(u,v):u\in\Z,\ k=v+(q/h)u g\in\Z^m,\quad
                 A_0\1\tr k\equiv Du\pmod b\}.
\end{equation}
This is a full lattice by the invertible rational coordinate change
$(u,v)\mapsto(u,k)$ and the finite-index congruence.
The functional $s(u,v)=u$ is primitive since $A_0$ is invertible
modulo $b$ and the sum of $k$ can be chosen freely.
We claim that $t=(h,0)$ is primitive in $K$.
For an axis vector $(u,0)$, integrality of $k$ is equivalent to
$ad\mid N_2u$ since $g$ is primitive. The congruence then reduces to
\[
 A_0\1\tr k-Du=(\rho N/d-D)u=-u/d\equiv0\pmod b .
\]
Thus $bd\mid u$. Writing $u=bdl$, integrality of $k$ gives
$a\mid N_2 b l$, so $a\mid l$ by the two coprimality conditions.
Conversely $u=h$ works. Hence $s(t)=h\ge r$.

For every label $i$, the vector $a_i=(p,v_i)$ lies in $K$, since
$k=v_i+Ng$ and $\1\tr v_i\equiv1\pmod m$. Likewise
$b_j=(q/h,Fv_j)$ lies in its dual, as
\[
 (u,v)\cdot b_j=k\tr Fv_j+(q/h)u(1-\1\tr v_j)
\]
is integral by $ad\mid m$. Their pairings give $X_N$.

In rank $r\ge3$ a primitive functional and vector of pairing $h\ge r$
admit a basis with both strictly positive. Use the normal form of
Section~\ref{sec:face} and make the $r-1$ tail coordinates all one.
Adding the first basis vector to each of the others gives functional
values one and vector coordinates $(h-r+1,1,\ldots,1)$.
Use this basis of $K$. The coordinates of $a_i$ and the evaluations
of $b_j$ are integral. Their growing terms are $(p/h)t$ and
$(q/h)s$ in these coordinates. They eventually dominate the fixed
tails $(0,v_i)$ and $(0,Fv_j)$.
There are only finitely many lattices to consider. In~\eqref{eq:split}
one needs $A_0,D$ modulo $b$ and $q$ modulo $hb$.
A basis can be found by integer elimination on the congruence and the
indicated rational change of coordinates. Comparing the finitely many
tails with their positive slopes gives a uniform effective threshold.
\end{proof}

\subsection*{The point at height \texorpdfstring{$m$}{m}}
Keep the point $v_*=(e_1,m)$ of~\eqref{eq:points} but allow either
sign and any symmetric integral unimodular $G$ in the general setup.
\par
\begin{theorem}\label{thm:power}
Let $z$ be a prime of $m$, $z^\nu\parallel m$. For $N=z^k$ with
$k$ sufficiently large, the original height-$m$ points satisfy
\[
             \rk X_N=r\quad\Longleftrightarrow\quad
             \delta_N>z^\nu .
\]
Necessity holds throughout the nonnegative domain for $k\ge1$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:base}. If $\delta_N=1$ the divisor obstruction
already excludes width $r$. Assume $\delta_N>1$. Since
$z\nmid\delta_N$, we have $m/z^\nu\ge2$.
The row at the last point of~\eqref{eq:points} is
$A_*=m A_U-\sum_{i=2}^m A_i$, by the affine coordinates. Every coordinate
vanishing on $A_U$ must vanish on all $A_i$ for $2\le i\le m$.
These $m$ rows including $A_U$ are independent, as a subset of the
first $m+1$ rows. Thus $A_U$ has at least $m$ positive entries and
$p=A_U s\ge m-1$. By transposition $q\ge m-1$ too.

If $z\nmid h$, then $h\le m\delta_N/z^\nu$. If $z\mid h$, the gcd
restriction shows at least one of $p,q$ is prime to $z$.
By the integrality of $mN/p$ and $mN/q$, that factor
divides $m/z^\nu$. If $\delta_N<z^\nu$,
the common upper bound $m\delta_N/z^\nu$ is at most
$m-m/z^\nu\le m-2$, a contradiction in either case. Equality of
$\delta_N$ and $z^\nu$ is impossible since $z\nmid\delta_N$.

Conversely put $M=m/z^\nu$, $d=\delta_N>z^\nu$.
In Lemma~\ref{lem:twofactor} use $a=1$, $b=M$,
$N_1=z^{\lfloor k/2\rfloor}$ and $N_2=z^{\lceil k/2\rceil}$.
Here $d\mid M$, $(N_1,M)=1$ and $Md>m$.
Both factors grow, proving sufficiency.
\end{proof}

\begin{example}[Same form and discriminant, different ranks]
Use $m=30$, $\gamma=w$ and the negative sign in Section~\ref{sec:face}.
Then $\rho=434$ and $\delta_{25^k}=3$ for every $k\ge1$. Hence the input from~\eqref{eq:points} has integer rank $32$ on these powers whenever the
input is nonnegative, by Theorem~\ref{thm:power}. Replacing only the
last point by $(e_1-e_3,1)$ gives rank $31$ for every sufficiently
large one by Theorem~\ref{thm:rescue}. The same congruence, form and
index therefore do not suffice for a test across the two families.
\end{example}

\subsection*{A finite start at height six}
\begin{proposition}\label{prop:64}
Take the particular $G$ of Section~\ref{sec:face} with $m=6$, the
original height-six point and negative sign. Every $N=4^k$ for
$k\ge3$ has integer rank seven. For $k=0,1,2$ there is a negative entry.
\end{proposition}
\begin{proof}
Here $\rho=14$ and the smallest entry of the perturbation is $-29$.
At $N=64$ take
\[
\setlength{\arraycolsep}{3pt}
 A=\bvec{6&5&4&0&1&0&8\\3&3&3&2&3&3&2\\5&2&2&2&1&5&0\\
 1&3&4&2&6&2&2\\1&3&3&3&4&2&3\\0&0&0&7&1&4&1\\
 3&2&2&3&3&3&2\\8&1&0&2&3&2&4},
\qquad B=\bvec{8&2&1&4&1&0&2&4\\5&2&1&3&3&2&2&1\\0&2&2&5&1&6&4&8\\
 4&4&3&8&4&9&5&2\\4&3&3&2&3&1&2&0\\0&7&9&2&8&6&6&4\\
 3&4&5&0&4&0&3&5}.
\]
Direct multiplication gives $AB=X_{64}$ and $\1\tr B=24\1\tr$.
For $k\ge3$, $4^k\equiv64\bmod24$ by induction. Replace $A$ by
$A+((4^k-64)/24)J$. The ordinary rank supplies the reverse inequality.
\end{proof}
The earlier tail proof used a pairing of nine for $k\ge11$.
The displayed certificate also marks every $N\ge64$ in the same class
modulo $24$. For $N=3^j$ or $N=2^i$ with $i$ odd
the gcd is one and width seven is excluded in the nonnegative domain.

\section{All last points on a prime-power sequence}\label{sec:catalog}
Return to the arbitrary admissible point and notation
of~\eqref{eq:general}. First we give a restriction that applies
at every $N$.

\begin{proposition}[Sign bound]\label{prop:f22}
Put $a=\#\{i:c_i>0\}$ and $b=\#\{i:c_i<0\}$. Every width-$r$
product satisfies
\[
              \min(p,q)\ge \kappa_*:=\frac{a+b}{1+a}.
\]
For supported $N$ the stronger bound
$\min(p,q)\ge (1+a+b)/(1+a)$ holds.
\end{proposition}
\begin{proof}
Write $C$ for the first $r$ rows of $A$. The invertible base forces
$C$ invertible and $A_*=\lambda\tr C$. A coordinate vanishing on
$C_U$ and all positive-coefficient facet rows must vanish on all
negative-coefficient rows too. The union of the former supports thus
contains $1+a+b$ independent rows in its coordinate space, and has
size at least $1+a+b$. At most one coordinate of $s$ can vanish.
Summing $C_i s=p$ over $U$ and the positive rows gives
$(1+a)p\ge a+b$. For supported $N$, Proposition~\ref{prop:defect}
gives $s>0$, retaining the additional unit in the support count.
Transpose to get the other bound.
\end{proof}

\subsection*{A finite decision independent of the exponent}
Let $z\mid m$ be prime, $Z_0=z^\nu\parallel m$, $M=m/Z_0$ and
$N=z^k$, $k\ge1$. Thus $\delta_N\mid M$ and $\delta_N\ne Z_0$.
A class $\xi=N\bmod M$ determines $\delta_N=\gcd(M,1+\rho \xi)$.

\begin{theorem}[Finite list of last points]\label{thm:catalog}
Fix $m,z,G,\sigma$. Consider a class $\xi$ attained by the powers.
\begin{enumerate}
\item If $\delta_N=1$, the rank over $\N$ is $r+1$ throughout
the nonnegative domain.
\item If $\delta_N>Z_0$, each fixed admissible last point gives
rank $r$ for all sufficiently large powers in the class.
\item If $1<\delta_N<Z_0$, form the following finite list, once
for the class and independently of the last point. Take all invertible
$C\in\{0,\ldots,M\}^{r\times r}$ for which
\begin{equation}\label{eq:list}
      w=M C^{-1}\1\in\Z_{>0}^r,\qquad C^{-1}H_\xi\in\Z^{r\times r}.
\end{equation}
Use any integer representative of $\xi$ in $H_\xi$. Then rank $r$
occurs eventually exactly for the points satisfying
\begin{equation}\label{eq:lasttest}
                 \lambda\tr C\ge0\quad\text{for some listed }C .
\end{equation}
For an exact decision at a specified $N$ require also
$C^{-1}H_N T\tr\ge0$ for the same $C$. The set of last points
passing~\eqref{eq:lasttest} is finite. All other admissible points
have rank $r+1$ throughout the nonnegative domain in this class.
\end{enumerate}
\end{theorem}
\begin{proof}
For $\delta_N=1$ the base argument forces $h=m$, exactly one zero,
and after transposition $p\mid N$, $q=mN/p$, $s>0$. Thus
$\gcd(p,m)=1$ by~\eqref{eq:packet}, impossible since $p>1$.

For $\delta_N>Z_0$, the sufficiency argument in
Theorem~\ref{thm:power} uses only the assumptions of
Lemma~\ref{lem:twofactor}. It works for every fixed last point.
The threshold may depend on that point.

Now suppose $1<\delta_N<Z_0$ and width $r$ occurs. If $z\nmid h$
then $h\mid M\delta_N<m$, a contradiction. Thus $z\mid h$, and
since $z\nmid1+\rho N$, at least one of $p,q$ is prime to $z$.
Transpose to choose $p$. Then $p\mid M$ since $p\mid mN$, so $p\le M<m$.

By Proposition~\ref{prop:defect} both directions are strictly positive
since $N$ is supported on $m$. Thus $p>1$ by distinctness of the rows.
Write $C=A_{1:r,:}$. Then $Cs=p\1$ and $s$ is positive integral.
Every entry of $C$ is at most $p$, and $w=(M/p)s$ is positive
integral. Full rank forces
\[
                 A=TC,\qquad B=C^{-1}H_N T\tr .
\]
The base columns of $B$ give the integrality condition
in~\eqref{eq:list} because $C^{-1}(H_N-H_\xi)=((N-\xi)/M)w\1\tr$.
The appended row gives~\eqref{eq:lasttest}.

Conversely these same formulas give integral factors whose product
is $X_N$ for every such $C$. The left factor is nonnegative by the
test. The right factor equals
\[
             C^{-1}H_\xi T\tr+\frac{N-\xi}{M}w\1\tr
\]
since $T\1=\1$. All entries increase strictly with $N$, giving both
the exact test and the eventual assertion. Finally $u=\lambda\tr C$
is a nonnegative integral row with $u w=M$. There are only finitely
many such rows, and each determines $\lambda\tr=uC^{-1}$ uniquely.
This also gives a direct enumeration of the entire list of points.
\end{proof}

Before any tests, a direct enumeration considers $(M+1)^{r^2}$
matrices. Even for $M=2$ and $r=7$ this gives $3^{49}$ candidates.
The graph criterion of Section~\ref{sec:graph} avoids this enumeration.
Section~\ref{sec:ternary} gives a direct test for subset points at $M=3$.

\begin{corollary}\label{cor:subset}
In the intermediate case of Theorem~\ref{thm:catalog}, width $r$
requires
\[
                1+a+b\le(1+a)M.
\]
For the points $v_*=(|S|+1)v_U-\sum_{i\in S}v_i$ with
$\varnothing\ne S\subseteq\{1,\ldots,m\}$, the exact eventual
answer is the union, over the list~\eqref{eq:list}, of the families
\[
       \left\{ S:\ \sum_{i\in S}C_{ij}\le(|S|+1)C_{Uj}
                     \text{ for every }j\right\}.
\]
In particular $|S|\le M-1$. The eventual answer on powers is
periodic in $k$, with period dividing the multiplicative order of
$z$ modulo $M$ when $M>1$.
\end{corollary}
\begin{proof}
Apply the supported bound of Proposition~\ref{prop:f22} with $p\le M$. The subset
test is~\eqref{eq:lasttest}. The period follows from dependence of
the eventual answer on $z^k\bmod M$ and the finiteness of classes.
\end{proof}

\begin{corollary}[An obstruction from the sizes of the coefficients]\label{cor:scale}
In the same intermediate case, take $d_*=1$ and
$(c_1,\ldots,c_m)=L b\tr$ for a nonzero integral column $b$ of
sum zero and $L\ge1$ integral. Width $r$ requires $L\le M-1$.
\end{corollary}
\begin{proof}
The row $D=\sum_{i=1}^m b_i C_i$ is nonzero by independence, with
$Ds=0$. Hence it has a negative entry, say at $j$.
Then $C_U+L D\ge0$ forces $C_{Uj}\ge L$. Since $C_U s=p\le M$,
equality $L=M$ would give $C_U=M e_j\tr$. Every entry of row $U$
of $X_N$ would be divisible by $M>1$, impossible since its facet
entries are $N$, prime to $M$.
\end{proof}

\begin{remark}[A coset description]\label{rem:coset}
For the row $b_j\tr$ of $C^{-1}V$ and the weights in~\eqref{eq:list},
integrality of $C^{-1}H_\xi$ is equivalent to
\[
 b_j\in -(\xi w_j/M)F^{-1}\1+\Z^m\quad\text{for every }j.
\]
Indeed the unit columns of $V\tr$ give these conditions by
unimodularity of $F$. The remaining column then follows since
$M\mid m$.
\end{remark}

\subsection*{Which column lattices can occur?}
The test~\eqref{eq:list} can be expressed in terms of a weighted row
sum, two congruences and a determinant. For a column $x$ indexed by
the base labels write
\[
 f(x)=\sum_{i=1}^m x_i,\qquad
 \widehat x=(x_1,\ldots,x_{m-1},x_U)\tr,\qquad
 g=F^{-1}\1=(\gamma\tr,\sigma)\tr .
\]
In this subsection $\xi$ denotes the residue of $N$ as
in Theorem~\ref{thm:catalog}. Every permutation matrix satisfies
\eqref{eq:list}, but none can satisfy~\eqref{eq:lasttest} since
an admissible $\lambda$ has a negative coordinate. We separate
this trivial lattice from the others.

\begin{theorem}[Column lattices]\label{thm:columns}
In the intermediate case of Theorem~\ref{thm:catalog}, a nonnegative
integral matrix $C$ of order $r$ other than a permutation matrix is
listed if and only if there are integers $p,l,\alpha$ with
\[
 p>1,\quad p\mid M,\qquad l\mid m,\quad 1\le l<p,\qquad
 (m/l)\alpha\equiv1+\xi\rho\pmod p
\]
such that $Cs=p\1$ for a positive integral $s$, $|\det C|=pl$
and each column $x$ of $C$ satisfies
\begin{equation}\label{eq:char}
 l\mid f(x),\qquad \alpha f(x)/l-\xi g\tr\widehat x\equiv0\pmod p .
\end{equation}
In particular $|\det C|\le M(M-1)$. The second index $l$ divides
$m$ and may have a prime factor absent from $M$, as in
Example~\ref{ex:six}.
\end{theorem}
\begin{proof}
Let $\Lambda=C\Z^r$ and $L=\Lambda+\Z\1$. The order $p$ of $\1$
modulo $\Lambda$ divides $M$ by the weight condition. Thus
$s=pC^{-1}\1$ is positive integral. If $p=1$, the rows of $C$
are distinct units, which we excluded. Each column of $H_\xi$ lies
in $\Lambda$, so $L$ contains $VFv_i$ for every base point.
Since the $v_i$ include the coordinate units and $F$ is unimodular,
$L$ contains $V\Z^m=\ker f$. Hence $L=\{x:l\mid f(x)\}$ for
some $l\mid m$, as $f(\1)=m$. Multiplication of indices gives
$|\det C|=pl$.

No column of $C$ can be supported only at $U$. Indeed $\xi\1+\sigma e_U$
lies in $\Lambda$ and $(\xi,p)=1$, so $e_U$ has order $p$ modulo
$\Lambda$. A column $k e_U$ would have $p\mid k$, hence $k=p$
by $Cs=p\1$. Every other entry in row $U$ would vanish, forcing
$p\mid \xi$ in row $U$ of $H_\xi$. Thus every column has facet sum at
least $l$. Summing the first $m$ rows of $Cs=p\1$ gives
$mp\ge l\sum_j s_j\ge l(m+1)$, proving $l<p$.

Identify $L/\Lambda$ with $\Z/p\Z$ by sending $\1$ to one.
The quotient map $\phi$ satisfies $\phi(VF e_j)=-\xi$ for every $j$,
so $\phi(Vu)=-\xi g\tr u$. Since $x=V\widehat x+f(x)e_m$, putting
$\alpha=\phi(l e_m)$ gives~\eqref{eq:char} on $\Lambda$.
Evaluation at $\1$ gives the asserted congruence for $\alpha$.

Conversely the expression in~\eqref{eq:char} defines a homomorphism
on $L$ taking $\1$ to one. Its kernel has index $pl$ in $\Z^r$,
so it equals the column lattice of $C$ by the determinant condition.
For every base label $i$ the column $\xi\1+VFv_i$ maps to
$\xi(1-\1\tr v_i)\equiv0\pmod p$ since $p\mid m$. This proves the
integrality test. The weights are $(M/p)s$, and $Cs=p\1$ bounds
every entry of $C$ by $p$.
\end{proof}

\section{Supported integers with several prime factors}\label{sec:rays}
The finite list for pure powers leaves a question about the other
parts of the exponent space. For example, when $m=30$ we can let
the exponents of two and five both grow, or hold the exponent of two
fixed while the exponent of five tends to infinity. These two limits
require different arguments.

\begin{theorem}[Reduction to finitely many sequences]\label{thm:rays}
Fix $m,G,\sigma$ and an admissible last point in~\eqref{eq:general}.
There is an effective $L$ with the following properties.
\begin{enumerate}
\item For any $N$ supported on $m$ with two distinct prime-power
parts exceeding $L$,
\[
                 \rk X_N=r+1\quad\Longleftrightarrow\quad \delta_N=1 .
\]
Here the prime-power part at $z$ is $z^{v_z(N)}$.
\item Up to finitely many integers, every departure from this
equivalence on supported inputs occurs on one of finitely many
sequences $N=A z^k$ with $z\mid m$ prime and $(A,z)=1$.
On each such sequence the rank is eventually periodic in $k$,
with period dividing the order of $z$ modulo $M=m/z^{v_z(m)}$,
interpreted as one for $M=1$. Its eventual values and a sufficient
start can be computed by a finite procedure.
\end{enumerate}
\end{theorem}
\begin{proof}
The case $\delta_N=1$ follows from Lemma~\ref{lem:base}.
Otherwise choose one large prime-power part as $N_1$, and put
$N_2=N/N_1$. Take $a$ to be the full part of $m$ at that prime,
$b=m/a$, $d=\delta_N$. Then $d\mid b$ because $(d,N)=1$,
and the two coprimality conditions in Lemma~\ref{lem:twofactor}
hold by construction. Here $abd=md>m$, and both $N_1,N_2$ exceed
the bound in that lemma. This proves the first assertion. If at most
one prime-power part exceeds $L$, all the other parts have only
finitely many choices. Their product is $A$.

Fix one resulting $A,z$, let $Z_0=z^{v_z(m)}$ and $M=m/Z_0$.
Consider $k\ge1$ in a fixed residue class of $z^k$ modulo $M$.
Then $\delta_N\mid M$ is fixed. For $\delta_N>Z_0$, use
Lemma~\ref{lem:twofactor} with $a=1$, $b=M$, $d=\delta_N$,
$N_1=z^{\lfloor k/2\rfloor}$ and $N_2=A z^{\lceil k/2\rceil}$.
Equality of $\delta_N$ and $Z_0$ is impossible.

It remains to consider $1<\delta_N<Z_0$. Put $D=MA$ and choose
$1\le \xi\le D$ representing $N$ modulo $D$. The class of $z^k$
modulo $M$ determines $\xi$. As in Theorem~\ref{thm:catalog},
$z\mid h$ and we may transpose a putative product to obtain
$z\nmid p$. Thus $p\mid D$. By Proposition~\ref{prop:defect}, both directions
are positive, even when $A>1$. Let $C$ be the first $r$ rows of
the left factor. Then $Cs=p\1$ with $s>0$. Both $C$ and $s$ have
entries bounded by $p$ because $C$ has no zero column.

Equivalently, use the same finite list as in~\eqref{eq:list} with
$D$ in place of $M$. Enumerate invertible $C\in\{0,\ldots,D\}^{r\times r}$
with
\begin{equation}\label{eq:strip}
      TC\ge0,\qquad w=D C^{-1}\1\in\Z_{>0}^r,\qquad
      B_\xi=C^{-1}H_\xi T\tr\ \text{integral}.
\end{equation}
Indeed $w=(D/p)s$ for an actual product. Necessity of integrality
and the converse construction both follow from
\[
         B_N=C^{-1}H_N T\tr=B_\xi+((N-\xi)/D)w\1\tr .
\]
For each listed $C$, the matrices $TC$ and $B_N$ give a product
as soon as $B_N\ge0$. All slopes are strictly positive, so this
inequality yields an explicit sufficient start. Requiring it at a
specified $N$ also gives an exact test in this intermediate class.
An empty list rules out width $r$ throughout the class. This proves
the second assertion.
\end{proof}

Here the initial search in the intermediate case has
$(MA+1)^{r^2}$ candidates for each fixed cofactor $A$ and residue
class. This bound establishes finiteness and can be very large.

Along each sequence $N=Az^k$ with $k\ge1$, the prime support of $N$
is fixed. The residue of $z^k$ modulo $M$ determines the eventual
rank on that sequence. We can therefore count exceptions by residue
classes of the exponent.

\begin{corollary}[Size of the correction]\label{cor:corr}
Let $E_{\rm supp}(x)$ count supported exceptions, and let $D(x)$
count supported $N\le x$ with $\delta_N=1$. There are computable
nonnegative rational numbers $\alpha_z$ such that
\[
 E_{\rm supp}(x)=D(x)+
       \sum_{z\mid m,\ z\ {\rm prime}}\alpha_z\frac{\log x}{\log z}+O(1).
\]
In particular changing the last point with the base fixed changes
the supported count by at most $O(\log x)$.
\end{corollary}
\begin{proof}
The gcd-one inputs always contribute when admissible.
On a remaining sequence $A z^k$ count the fraction of exponent
classes in one eventual period giving an exception with $\delta_N>1$.
Multiply this fraction by $\log x/\log z$ with a bounded error.
For fixed $z$ the sequences have distinct $z$-free parts. Sequences
for distinct primes intersect only in a bounded set, since each
unbounded term has exactly one part above $L$. Summation gives the
formula.
\end{proof}

\begin{example}
In the order-32 comparison of Section~\ref{sec:rescue} with
$\rho=434$, consider $N=4^i25^j$ for $i,j\ge1$. Here $\delta_N=3$
since $N\equiv1\pmod3$. For each fixed admissible last point,
sufficiently large $i$ and $j$ give rank 31 by
Theorem~\ref{thm:rays}. On the edge $i=0$, the two points of the
comparison have different eventual ranks. This shows why one cannot
replace the two size conditions by a bound on $N$ alone.
\end{example}

\section{The graph at complementary modulus two}\label{sec:graph}

Suppose $M=2$ and $\delta_N=2<Z_0$ in
Theorem~\ref{thm:catalog}. Thus $m=2z^\nu$ with $z$ an odd prime,
$N=z^k$ and $\rho$ odd. Set $\gamma=G^{-1}\1$ and extend its list
of entries by $\gamma_m=0$. There is a much smaller test than
enumerating all matrices in~\eqref{eq:list}.

\begin{theorem}[Odd cycle criterion]\label{thm:cycle}
Consider $r$ named rows, one for each base label, and $r$ vertices
representing the inner coordinates. Use some labels for separate
unit rows, each at its own isolated vertex. On the remaining vertices
take a connected simple graph with just one cycle, of odd length.
Use the remaining labels bijectively on the edges. Each edge gives
the row with ones at its two endpoints and zeros elsewhere. Require
the cycle labels to be
\begin{equation}\label{eq:cycle}
       \{U\}\ \cup\ \{i\le m:\gamma_i+\epsilon\equiv1\pmod2\}
                \qquad (\epsilon=0\text{ or }1).
\end{equation}
These and the permutation matrices are precisely the matrices $C$
in~\eqref{eq:list}.
Consequently the last point works eventually if and only if for
one such graph the sum of the affine coefficients at each vertex
is nonnegative, counting a unit row at its own vertex.
\end{theorem}
\begin{proof}
Let $w=2C^{-1}\1$. Invertibility and $Cw=2\1$ show that each
$w_i$ is one or two. A column of weight two occurs in exactly one
row, a unit row. A remaining row cannot be twice a unit, since then
the corresponding row of $H_N$ would be even. Row $U$ contains $N$.
Every facet row contains $N$ in column $U$. Hence all remaining rows
are edges between distinct weight-one vertices. Repetition is
impossible. If there are no edges, $C$ is a
permutation matrix. Such matrices pass~\eqref{eq:list} but
$\lambda\tr C\ge0$ would force $\lambda$ to be a coordinate
column, excluded by the distinctness and height conditions.
Assume henceforth that an edge occurs.

For the incidence matrix criterion used next, see
\cite[Lemma 2.18 and its proof]{Bapat}. We include the argument to
track the arithmetic restrictions on the edge labels.
Each connected edge component has as many edges as vertices, by
invertibility on the component. Removing a spanning tree therefore
leaves one extra edge. The resulting cycle is odd, since a bipartite
component has a nonzero alternating null vector. Deleting leaves
by determinant expansion reduces the absolute determinant to that
of an odd cycle, which is two by the two possible cyclic matchings.

Let $a$ be the indicator of the labels on one such cycle. Then
$a\tr C=0\bmod2$ and $a\tr\1=1\bmod2$, whence $a\tr H_N=0\bmod2$.
The columns of $V\tr$ include all coordinate units. Thus
$VF V\tr a=\1\bmod2$ forces $V\tr a=F^{-1}\1\bmod2$.
Conversely this equality gives the required zero since
$V\1=\1\bmod2$. In particular $a_U=1$ and
$a_i-a_m=\gamma_i\bmod2$ for $i<m$. Every cycle contains the label
$U$, so there is just one edge component.

Conversely, either prescribed cycle set has odd size since
$\sum_{i<m}\gamma_i$ and $m$ are even. A graph as in the statement
has determinant of absolute value two and satisfies the weight
condition. Its column lattice is contained in the kernel of the
single parity check $a\tr$, and both have index two. Thus
$a\tr H_N=0\bmod2$ gives $C^{-1}H_N$ integral.
The vertex sums are exactly the entries of $\lambda\tr C$.
\end{proof}

\begin{corollary}\label{cor:nos}
When $M=2$ and $\delta_N=2$, no nonempty $S$ in
Corollary~\ref{cor:subset} gives width $r$, at any admissible power.
\end{corollary}
\begin{proof}
Each $C_i$ with $i\in S$ would be supported on the endpoints of
edge $U$. A unit row is on an isolated vertex, and another edge
on these two endpoints is impossible.
\end{proof}

\begin{corollary}[Height and coefficients]\label{cor:twoheight}
Under the same hypotheses every last point giving width $r$ has
$d_*=1$ and $|c_i|\le2$ for all facet labels.
\end{corollary}
\begin{proof}
Write $u=\lambda\tr C$. The equality $uw=2$ excludes a unit at
an isolated vertex, since that would reproduce a base row. Thus
$u=f_a\tr+f_b\tr$ for two vertices in the edge component, possibly
equal. Express a single unit at a cycle vertex as one half of the
alternating sum of the incident cycle rows taken around the odd
cycle, with both end signs positive. A unit off the cycle is its
first path edge minus the unit at the next vertex towards the cycle.
Iterating gives coefficients of absolute value at most one off the
cycle and one half on it. Adding the two expressions and using
uniqueness yields the bound two, improved to one on the cycle.
Edge $U$ is on the cycle and $d_*\ge1$.
\end{proof}

\subsection*{A comparison at the first admissible power}
Take $m=6$, $z=3$, $\sigma=-1$ and
\[
   G=\bvec{47&1&-2&-3&-5\\1&0&0&0&0\\-2&0&1&0&0\\
                       -3&0&0&1&0\\-5&0&0&0&1}.
\]
Its determinant is $-1$, $\gamma=(1,2,3,4,6)\tr$, $\rho=15$,
and $\delta_N=2$ on every positive power of three. The middle row of the table tests what
happens if even the signs and positions of the coefficients are fixed.
All heights here are one.
\[
\begin{array}{l|c|r|c|c}
 y_*&\kappa_*&\min(X_N-NJ)&\text{first admissible }3^k&\rk X_{3^k}\\\hline
 e_1-e_2&1&-38&81&7\\
 2(e_1-e_2)&1&-74&81&8\\
 4e_1-e_2-e_3-e_4-e_5&5/2&-158&243&8
\end{array}
\]
The ranks apply at every admissible power. For the last row use Proposition~\ref{prop:f22}
and $p\le2$ after orientation. For the second use
Corollary~\ref{cor:scale}. For the first take
\[
 C_i=f_i\tr+f_{j_i}\tr,\qquad
 (j_1,\ldots,j_7)=(4,4,4,6,7,5,2)
\]
with $f_i$ the seven coordinate columns. Use $A=TC$,
$B=C^{-1}H_N T\tr$. The extra row is $f_1\tr+f_7\tr$.
The cycle labels are $2,4,6,5,U$, as allowed by~\eqref{eq:cycle}.
For direct verification, the matrix $2B-NJ$ is
\[
 \bvec{63&1&-3&-5&-7&-49&-1&61\\
 -29&-1&1&1&3&25&-1&-29\\
 -35&-1&3&1&3&29&-1&-35\\
 31&1&-1&-1&-3&-27&1&31\\
 -39&-1&1&1&5&33&1&-37\\
 -37&-1&1&3&3&31&-1&-37\\
 29&1&-1&-1&-3&-25&-1&27}.
\]
This proves sufficiency for every odd $N\ge49$, including the first admissible power. The exhaustive graph check
is separate. Up to vertex names it tests 2116 graphs. Respectively
42, zero and zero pass the vertex test. Fourteen of the first group
already work at $81$.

\subsection*{The same distinction for integral Gram matrices}
\begin{proposition}\label{prop:twogram}
For every $m=2z^\nu$ with $z$ an odd prime and $\nu\ge1$, take
$D=I_{m-1}+e_1 e_2\tr$, $G=D\tr D$ and $\sigma=1$.
Use $v_*=(L(e_1-e_2),1)$ with $L$ a positive integer.
On powers $N=z^k$, $k\ge1$, all $L\ge2$ give rank $m+2$
whenever the matrix is nonnegative. For $L=1$ the rank is $m+1$
at every such power $N\ge m+5$.
\end{proposition}
\begin{proof}
Here $\gamma=\1-e_2$, $\rho=m-1$ and $\delta_N=2$, so the
higher ranks follow from Corollary~\ref{cor:scale}. For $L=1$ use
\[
 C_2=f_U\tr+f_2\tr,\quad C_U=f_U\tr+f_m\tr,\quad
 C_i=f_i\tr+f_2\tr\quad (i\le m,\ i\ne2).
\]
The cycle is $2,m,U$ and the added row is $f_1\tr+f_m\tr$.
Take $A=TC$ and $B=C^{-1}H_N T\tr$. To check the bound put
$R=VFV\tr T\tr$, $K=2B-NJ$. Then
\[
 K_2=R_2+R_m-R_U,\qquad K_U=R_2-R_m+R_U,\qquad
 K_i=2R_i-K_2\quad(i\le m,\ i\ne2).
\]
For $i\in\{1,\ldots,m-1\}$ the facet block of $R$ on those
indices is $G$ with leading block $\left(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\right)$
and remaining identity. The first $m-1$ entries of row $m$ are
$(-2,-3,-1,\ldots,-1)$, $R_{mm}=m+2$ and $R_{m*}=1$.
Row $U$ is zero on the facet and one at $U,*$. Thus $K_2$ is
$-1$ except for $m-1$ in column $m$. Row $K_U$ reaches $-m-5$
there. For $i\ne2,U$ the bound follows from $R_i\ge-3$ and
$K_2\le m-1$. All entries of $K$ are odd by the cycle criterion.
This proves the stated product.
\end{proof}

\subsection*{Two complete enumerations at order eight}
For $m=6$ each of the preceding two forms gives 2116 graphs up to
vertex names. For either form there are exactly 320 admissible last
points that ever give rank seven on powers of three. Their first
powers with rank seven are distributed as follows.
\[
\begin{array}{l|rrrrrrr}
 &3&9&27&81&243&729&\text{total}\\\hline
 \text{Indefinite}&0&0&0&195&89&36&320\\
 \text{Gram}&34&35&212&39&0&0&320
\end{array}
\]
For the Gram form and $y_*=e_1-e_2$, $d_*=1$, exactly 281 graphs
pass the vertex test. The least odd parameter for these graph
products is 11. The input is nonnegative from 3, so the rank is
eight at $3,9$ and seven at every power of three from $27$.

Here are details of the finite check in \texttt{census.py}.
Start the cycle order at $U$ and identify reversals. Name each
cycle vertex by its outgoing edge. Each remaining label names
either an isolated vertex or a vertex together with its edge to
a parent. Reject parent chains ending at an isolated vertex or
cycling outside the given cycle. These choices recover every graph,
since the path to its cycle is unique for every nonisolated vertex
off the cycle. For each graph enumerate the unordered pairs with
repetition in Corollary~\ref{cor:twoheight}. Retain $uC^{-1}$ if it
is integral, has positive last entry and differs from the unit at
$U$. Its sum is automatically one. For each retained row form
$K=2C^{-1}VFV\tr T\tr$. The least eligible power for that graph is
the first $3^k$, $k\ge1$, with $3^k w_i+K_{ij}\ge0$ at every entry.
Keep the smallest such power for each distinct row across all graphs.
Integrality follows from the cycle criterion.

\section{A finite decision for the two early segments}\label{sec:finite}
The following reduction is exact for arbitrary $m$ in the height-one
family when $\delta_N=1$. It lets us distinguish a failure of the two
constructions in Section~\ref{sec:oneheight} from nonexistence of a
factorization.

\begin{theorem}[Finite normal form]\label{thm:finite}
Assume $\delta_N=1$ in~\eqref{eq:shortX}, with last point
$v_*=v_U+v_a-v_b$ and hence $A_*=A_U+A_a-A_b$ for width $r$.
To decide width $r$ consider
every $pQ=N$ with $p>1$ prime to $m$. Seek an integral $m\times n$
matrix $E$ whose columns are a basis of $\mathcal L_m$ and for which
\[
  C=QJ+EY\tr\ge0,\qquad
  R=[Y_{1:m,:}G\ \ p\1]\,[E\ \ \1]^{-1}\in\N^{m\times m}.
\]
Let $x=(R_b-R_a)_+$ be a row, taking positive parts entrywise, and
put $\mu=p-x\1$. The test accepts if
\[
        \mu\ge1,\qquad
        \mu Q\1\tr+\sigma d\tr-xEY\tr\ge0 .
\]
Width $r$ occurs exactly when some test accepts. One can restrict to
$pE\gamma\equiv\1\bmod m$. All these searches are finite.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:base} orient the factors with $t=(\1,0)$,
$s=(\1,\mu)$, in column notation. The left factor has core $R$ in
its first $m$ rows and columns, and its last column is $c d$ with a
positive integer $c$. The row and column sums of $R$ equal $p$ by
$As=p\1$ and the average over the facet. The first $m$ rows are
independent, so $R$ is invertible. Thus the upper block of $B$ is
$C=QJ+EY\tr$ with $E=R^{-1}Y_{1:m,:}G$. Evaluating on the first $n$
columns shows $E$ is integral. Also $\1\tr E=0$. Replacing the last
row of $R$ by $\1\tr$ gives an integral matrix $R'$ mapping $E$ to
$\binom G0$. Adjoining $f_m$ to $E$ and taking determinants in
$R'[E\ \ f_m]$ gives absolute determinant one. This proves the basis
property, and $R'(pE\gamma-\1)\equiv0\bmod m$ proves the congruence.

At column $U$ the last entry of $B$ is $\mu Q+\sigma/c$, by
multiplying the row at $U$ whose first $m$ entries sum to $p-c\mu$.
Thus $c=1$. Write $x'$ for those first $m$ entries. The last row has
core $x'+R_a-R_b$ by affine dependence, hence $x'\ge x$. The last row
of $B$ is $N\1\tr+\sigma d\tr-x'C$. Decreasing $x'$ to $x$ preserves
nonnegativity and increases or preserves $\mu=p-x\1$. This gives
the exact test. Conversely use
\[
     A=\begin{pmatrix}R&0\\ x&1\\ x+R_a-R_b&1\end{pmatrix},
 \qquad B=\binom{C}{\mu Q\1\tr+\sigma d\tr-xEY\tr}.
\]
Multiplication gives $X_N$. Each of the first $n$ columns of $C$ sums
to $mQ$ and determines a column of $E$, proving finiteness.
\end{proof}

\subsection*{Computer-assisted result and audit trail}
For the two inputs of Theorem~\ref{thm:fable}, the following lists
give \emph{all} additional failures in their respective positive
domains. Here $N$ denotes the unshifted parameter, and the full failure
set also includes every supported integer in that domain.
\[
\begin{array}{c|c|l|c}
 &\text{domain}&\text{additional }N&\text{exact support from}\\\hline
 -& N\ge29&29,31,37,41,43,47&48\\
 +& N\ge16&17,19,20,21,22,23,25,26,29,31&32
\end{array}
\]
This is a finite computation with the preceding theorem. None of the
infinite-family proofs uses this calculation.

\emph{Positive certificates.} For each sign the file \texttt{seeds.txt}
gives eight products indexed by the $(p,Q)$ below.
\[
\begin{array}{c|cccc|cccc}
   &\multicolumn{4}{c|}{p\equiv1\bmod6}&\multicolumn{4}{c}{p\equiv5\bmod6}\\
 -&(7,5)&(13,3)&(19,2)&(61,1)&(5,6)&(11,3)&(17,2)&(53,1)\\
 +&(7,4)&(13,3)&(19,2)&(37,1)&(5,6)&(11,3)&(17,2)&(41,1)
\end{array}
\]
The files verify $A(\1_6,\mu)\tr=p\1$ in block notation and
$\1_6\tr B_{1:6,:}=6Q\1\tr$. Increasing $p$ by six adds one to the
first six entries of every row of $A$. Increasing $Q$ by one adds
the column $(\1_6,\mu)$ to every column of $B$. These changes
multiply correctly together. At $N\ge61\cdot6$ the full coprime
part works immediately when it exceeds one. Trying all splits below
that bound leaves precisely the two lists.

\emph{Exclusions for $Q=1$.} The test is monotone under the same
increments, so one need only exclude the greatest remaining $p$ in
each unit class with $Q=1$. For each row $e$ of $E$ enumerate the
compositions of $6Q$ into the six entries of the corresponding row
of $C$ on the facet. Subtract $Q$ from the first five entries to get
$e$. Check $Q+e_1-e_4\ge0$ and $pe\gamma\equiv1\bmod6$.
The six rows are distinct since the left kernel of $E$ is spanned
by $\1$. Choose five rows in lexicographic order, require their
negative sum to be an available larger sixth row, and test the first
five rows for absolute determinant one. This minor condition is
equivalent to the basis condition by projection off the last coordinate.
The exhaustive counts by sign are
\[
\begin{array}{c|r|r|r|r|r}
 &p&\text{rows}&\text{zero-sum sets}&\text{bases}&\text{accepted}\\\hline
 -&43&60&12261&1765&0\\
           &47&66&11835&1557&0\\
 +&31&66&11835&1557&0\\
           &29&60&12261&1765&0
\end{array}
\]

\emph{Exclusions for $Q>1$.} For the Gram case five splits remain,
$(5,4)$, $(5,5)$, $(7,3)$, $(11,2)$ and $(13,2)$. For clarity we describe the
additional pruning in \texttt{early.py}. Combine a possible column $v$
of $R$, a composition of $p$ into six parts, with a possible row $e$
of $E$ as above. The necessary compatibility between row $i$ and
column $j$ is
\[
   e_i G^{-1}(6v_{j,1:5}-p\1)=6[\,i=j\,]-1 .
\]
Indeed the matrix $E G^{-1}(R_{1:5,:}-pJ/6)$ acts as the identity
on the columns of $E$ and kills $\1$, so equals $I-J/6$. Append
$(v_4-v_1)_+,(v_1-v_4)_+$ to $v$ and use the corresponding full row
of $C$ to form a nonnegative outer product. Partial sums cannot exceed
$X_N$ entrywise. Recursively select pairs with compatible diagonal and
cross values, subtracting their products from the remaining matrix.
Sort the columns by decreasing $(v_1-v_4)_+$ and keep their indices
strictly increasing, breaking ties by enumeration order. This loses
nothing because $R$ is invertible and simultaneous internal permutations
are free. The first positive part must be nonzero since rows one and
four are distinct with the same sum. No branch reaches six pairs.
The full supplement includes \texttt{checks/early.py}, the initial products
in \texttt{checks/seeds.txt} and the node counts in \texttt{checks/early.txt}.

\section{Smaller sufficient starts at order 32}\label{sec:seed32}
\begin{proposition}[Computer-assisted bound]\label{prop:better}
For the two perturbations $W$ of Example~\ref{ex:32}, respectively,
the equivalence
\[
 \rk(NJ+W)=32\quad\Longleftrightarrow\quad
 N=2^i3^j5^k\quad(i,j,k\ge0)
\]
holds from $N=6\,087\,934$ for the negative sign and from
$N=14\,629\,141$ for the Gram case. These are sufficient bounds.
\end{proposition}
\begin{proof}
The supported side follows at once from $30\mid\rho$ and
Lemma~\ref{lem:base}. For the other side use $P=R_{30}(N)>1$,
$Q=N/P$ and $u=P\bmod30$. A seed at $(p,q)$, $p\equiv u\bmod30$,
consists of nonnegative integral factors of width 31 satisfying
\[
 A=[R\ d],\qquad B=\binom{C}{v\tr},\qquad
 AB=pqJ+W,\qquad
 R\1+b d=p\1,\qquad \1\tr C=30q\1\tr .
\]
Here $d$ has thirty zeros and two ones. In type P take $b=u$,
in type C take $b=p-1$.

First increase $p$ by 30 with $q$ unchanged. For type P add one
to every entry of $R$. For type C add one only to its first thirty
rows and add $30q$ to each entry of $v$. The product increases by
$30qJ$ and the seed identities persist, with the new value of $b$.
Then increase $q$ by one by adding one to every entry of $C$ and
$b$ to every entry of $v$. The product increases by $pJ$ at the
current value of $p$. Thus $(P,Q)$ is covered whenever $P\ge p$
in the class and $Q\ge q$.

For each residue, list seeds in increasing $p$ with decreasing $q$,
starting at the smallest $p>1$ and ending with $q=1$.
Write $s(t)$ for the greatest positive integer at most $t$ supported
on $2,3,5$. Any uncovered pair is between consecutive seeds
$(p_i,q_i)$ and $(p_{i+1},q_{i+1})$ in the sense that
$p_i\le P<p_{i+1}$ and $Q<q_i$. Since $Q$ is supported,
\[
                 N\le(p_{i+1}-30)\,s(q_i-1).
\]
Here are the maxima of this bound by class and the numbers of seeds.
\[
\begin{array}{r|rr|rr}
 u&\#\,-&\text{negative bound}&\#\,+&\text{Gram bound}\\\hline
 1&5&5912190&4&14645340\\
 7&4&4586409&4&7675904\\
 11&4&3821067&4&5071005\\
 13&7&6065000&5&11147868\\
 17&8&6085800&5&11689984\\
 19&4&4464570&4&7529250\\
 23&4&4823361&4&11739136\\
 29&5&6087933&4&10271610
\end{array}
\]
The finite certificates are the two \texttt{*\_products.json} files
in the full supplement's \texttt{checks} directory. The independent checker
\texttt{verify32.py}
rebuilds both perturbations using integer arithmetic, verifies each
of the 75 products and seed identities, and computes all maxima by
successive trial division by $2,3,5$. For example the Gram class one
uses $(31,7445)$, $(1441,560)$, $(27151,30)$, $(261781,1)$, and
$(27151-30)\cdot540=14645340$. This proves the negative bound
and gives a preliminary Gram bound.

For the Gram case, suppose $N>14\,629\,140$ is still uncovered.
Only class one remains. Its first and third gaps give bounds at
most $1411\cdot7444$ and $261751\cdot29$, respectively. In the
middle gap $P\le27121$ and $Q\le540$. The next smaller supported
value of $Q$ is 512, and $27091\cdot540=14\,629\,140$.
Hence $(P,Q)=(27121,540)$ is the only possibility.
But $27121=37\cdot733$ and the lifting argument never required
the second parameter to be supported. Use $(37,733\cdot540)$
with the seed $(7,8406)$ instead. This proves the stated Gram
bound. Both starts give strictly positive inputs. The check
\texttt{divisor32.py} also tests all divisors at the remaining
endpoints. Failure of these seeds to cover an integer would not
exclude a different product.
\end{proof}

\begin{remark}
The certificates use modified path bases and rank-one changes of
the circulant. The verification needs only the initial products
and the two increments in the proof.
\end{remark}

\section{Subset points at complementary modulus three}\label{sec:ternary}
Suppose $M=3$ and $1<\delta_N<Z_0$. Thus $\delta_N=3$,
$m=3Z_0\ge12$ and $\xi=N\bmod3$ is a unit.
Extend $\gamma$ by $\gamma_m=0$ when indexing facet labels.
Write $\mathcal{R}_i$ for row $i$ of $H_\xi$ and $\mathcal{R}_{ik}$ for its $k$th entry.

\begin{corollary}[A ternary test]\label{cor:ternary}
For a nonnegative integral $C$ other than a permutation matrix,
the list~\eqref{eq:list} has the following equivalent description.
Require $Cs=3\1$ with $s$ positive integral, and
$|\det C|=3$ or $6$. In the latter case every column must have
even facet sum. In both cases require, for some $\epsilon\bmod3$,
\begin{equation}\label{eq:beta3}
 \beta\tr C\equiv0,\qquad \beta_U=-\xi\sigma,\qquad
 \beta_i=-\xi\gamma_i+\epsilon\quad(1\le i\le m)\pmod3 .
\end{equation}
\end{corollary}
\begin{proof}
In Theorem~\ref{thm:columns}, $p=3$ and $l=1$ or $2$.
For $l=2$ the even column sums on the facet imply that $3m$
is even by $Cs=3\1$. Hence $l\mid m$ in both cases and $3\mid m/l$.
The condition on $\alpha$ is automatic and $\epsilon=\alpha/l$
is arbitrary in the field. This gives~\eqref{eq:beta3}.
\end{proof}

\begin{theorem}[All subset points for $M=3$]\label{thm:sub3}
Let $v_*=(|S|+1)v_U-\sum_{i\in S}v_i$ for a nonempty subset
of the facet labels. Every singleton gives rank $r$ eventually in
the class. A pair gives rank $r$ eventually if and only if it can
be ordered $(i,j)$ so that
\begin{equation}\label{eq:pair}
                 y_i-y_j\equiv \xi\gamma\pmod3 .
\end{equation}
There is at most one such ordered pair. Every other nonempty
subset gives rank $r+1$ at every admissible power in the class.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:subset} only sizes one and two can pass.
Permutation matrices cannot pass~\eqref{eq:lasttest}.

\emph{Singletons.}
For $S=\{i\}$ choose $\epsilon$ in~\eqref{eq:beta3} so that
$\beta_i=-t$ where $t=\beta_U\ne0$. The full sum of the labels is
$-\xi\rho=1\bmod3$, so the remaining $r-2$ labels form a column $b$
of sum one modulo three. There is a nonnegative integral square
matrix $R$ on these labels with row sums three, $|\det R|=3$ and
$b\tr R=0\bmod3$. Indeed, apply the sorted gaps construction in the
proof of Theorem~\ref{thm:rescue} with $\ell=3$ and any ordering
of these labels. Up to the verification of the congruence, that
construction uses only the sum of the labels.

Choose a row with nonzero label and split a column containing a
positive entry there into two columns by removing one unit at that
row and placing it in a new column. The two columns have opposite
nonzero $b$-sums. Order them to have sums $t,-t$, and add a third,
zero column. On these three columns take
\[
                    C_U=(1,1,1),\qquad C_i=(2,0,1)
\]
with zeros elsewhere in both rows. Then $\beta\tr C=0\bmod3$.
Subtracting row $U$ from row $i$, adding the first split column to
the second, and expanding along the difference row and the zero
column of the old rows gives $|\det C|=|\det R|=3$.
All row sums are three, and $2C_U-C_i$ is nonnegative.
Corollary~\ref{cor:ternary} proves sufficiency.

\emph{Necessity for pairs.}
Suppose $3C_U-C_i-C_j\ge0$. These three independent rows lie
on the support of $C_U$. Since $Cs=3\1$, there must be exactly
three columns there, all of weight one, with $C_U=(1,1,1)$.
Neither facet row can be a triple unit, since its product with
$C^{-1}H_\xi$ has entry $\xi$ in column $U$. Thus each is a permutation
of $(2,1,0)$. Relative to $C_U$ each moves one unit from one
column to another. The two moves cannot end at the same column
by the inequality. They cannot start at the same column either,
since then $C_i+C_j=0\bmod3$ but $\mathcal{R}_{iU}+\mathcal{R}_{jU}=2\xi\ne0\bmod3$.
Reverse moves violate independence. Hence the moves form a path,
and we can order the two labels and the columns so that
\begin{equation}\label{eq:path3}
  \begin{pmatrix}C_U\\C_i\\C_j\end{pmatrix}_{\rm supp}
       =\bvec{1&1&1\\2&0&1\\1&2&0}.
\end{equation}
Consequently $C_i-C_j\equiv C_U$, so $\mathcal{R}_i-\mathcal{R}_j\equiv \mathcal{R}_U$.

In the coordinate columns of the facet, the last congruence reads
$G(y_i-y_j)\equiv \xi\1$, equivalent to~\eqref{eq:pair}.
Conversely~\eqref{eq:pair} implies $\1\tr\gamma=0\bmod3$, since
all facet coordinate sums are one modulo three. Hence $\xi+\sigma=0$
modulo three by $1+\xi\rho=0$ there. This gives the column at $U$,
and the column at $m$ follows from $-(m-1)\equiv1$. Thus the two
congruences are equivalent.

\emph{Sufficiency and uniqueness.}
Use the block~\eqref{eq:path3} and a separate unit row and column
for every other label. The weights are one on the block and three
elsewhere. Its column lattice is the kernel of
$x\mapsto x_i-x_j-x_U\bmod3$ since both have index three.
Thus $C^{-1}H_\xi$ is integral and $3C_U-C_i-C_j=(0,1,2)$ on
the block. Finally the only linear relations among the $m$ facet
vectors over the field are multiples of their all-ones relation.
Two ordered differences that coincide would give a relation
supported on at most four labels, hence the zero relation.
This identifies the ordered labels uniquely.
\end{proof}

\begin{example}[Two heights on one Gram base]\label{ex:F24}
Take $m=12$, $\sigma=1$, $G=D\tr D$ with $D=I_{11}+e_1e_2\tr$.
Here $\rho=11$. On $N=4^j$, $j\ge1$, we have $\xi=1$ and
$\delta_N=3$. No pair works since $\xi+\sigma\ne0\bmod3$.
For $S=\{2\}$ and $\{m\}$ the two points $(-e_2,2)$ and
$(\1,2)$ both give rank 13 from $N=64$ on this sequence.
The same certificate works for $(e_1-e_2,1)$. On the other
powers $2\cdot4^j$ the rank is 14 whenever defined, since
$\delta_N=1$.

Indeed take rows $U,2,m$ equal to $(1,1,1),(2,1,0),(2,0,1)$
on three columns and zero elsewhere. Each remaining row has a
unit on its own fresh column and has entries $(2,0,0)$ on the
block for label 1, $(0,1,1)$ otherwise. The determinant has
absolute value three. For each of the three points $TC\ge0$.
Direct multiplication gives $K=3C^{-1}VFV\tr T\tr$ with all
entries $-1\bmod3$ and minimum $-31$ in each case. Hence
$(NJ+K)/3$ works as the right factor from $N=31$ in this residue,
giving the claimed power. This is a sufficient start.
\end{example}

\begin{example}[A pair at the first admissible power]\label{ex:pair}
Keep $m=12$ and $\sigma=1$, but let the columns of $D$ be
\[
 e_1,\quad -e_1+e_2+e_3,\quad e_2,\quad
 e_1+e_j\quad(4\le j\le11),\qquad G=D\tr D .
\]
The matrix $D$ is unimodular, $\gamma=2e_1+e_2$ and $\rho=4$.
For $N=2\cdot4^j$ we have $\xi=2$ and $\delta_N=3$, with
$2\gamma\equiv e_1-e_2$. Thus the unique pair is $\{1,2\}$.
For $v_*=3v_U-v_1-v_2$ the rank is 13 at every admissible
power in this class, starting at 32. On powers $4^j$ it is 14
whenever defined.

Indeed $\min W=-9$ in~\eqref{eq:general}. Use~\eqref{eq:path3}
with separate units as above. Writing $w=3C^{-1}\1$ and
$K=3C^{-1}VFV\tr T\tr$, direct evaluation gives
$\max_{a,b}(-K_{ab}/w_a)=11$. Thus
$(Nw\1\tr+K)/3$ is nonnegative from 11 and integral in the
class. The short products and both examples are checked in
\texttt{ternary.py}.
\end{example}

\begin{example}[Determinant six occurs]\label{ex:six}
For $m=3\cdot2^\nu$, $\nu\ge2$, both determinants in
Corollary~\ref{cor:ternary} occur even for the same singleton and
the same Gram form. Take $D$ with first column $e_1$ and columns
$e_1+e_j$ for $2\le j<m$, $G=D\tr D$, $\sigma=1$. Then
$\gamma=e_1$, $\rho=2$, and $N=4^j$, $j\ge1$, gives $\xi=1$ and
$\delta_N=3$. For $S=\{1\}$ the singleton construction already
gives determinant of absolute value three.

Write $f_i$ for unit rows of length $m+1$, using the cyclic successor
$i^+$ on $1,\ldots,m$ and reserving $f_U$ for the extra column.
Set
\[
 C_i=f_i+f_{i^+}+
 \begin{cases}f_1&i=1,3,\\ f_U&\text{otherwise},\end{cases}
 \qquad C_U=f_1+2f_2 .
\]
Every row sum is three, all facet sums are even, and
$2(C_1+C_U)\equiv0\pmod3$, as required with $\epsilon=0$.
To compute the determinant replace row 1 by the alternating sum
of the facet rows, starting with a plus. This gives $2(f_1-f_U)$.
After extracting two, eliminate $f_U$ by setting it equal to $f_1$.
Rows $m,m-1,\ldots,2$ then eliminate the corresponding coordinates
with unit pivots, alternately giving $-2f_1$ and $f_1$ for their
classes in the quotient. Thus $f_2=-2f_1$ there and row $U$ gives
$-3f_1$. The absolute determinant is six. Finally $2C_U-C_1=3f_2$,
so the same last point works. In particular the bound in
Theorem~\ref{thm:columns} is sharp for $M=3$.

For a numerical check take $m=12$. The facet column sums are
$4,2,\ldots,2,10$, with eleven twos. Thus $l=2$ while $p=M=3$.
Together with the singleton construction and permutations, this
gives all three possible absolute determinants $6,3,1$ on the
list for this base. Only $6$ and $3$ occur here for the singleton.
For $T$ appending the row $2e_U\tr-e_1\tr$, put
$K=3C^{-1}VFV\tr T\tr$. At this size $\min K=-451$, and each
entry is $-1\bmod3$. At $N=1024$ the right factor
$(NJ+K)/3$ has minimum entry $191$. The check \texttt{ternary.py}
verifies the product over the integers.
\end{example}

\section{Interior configurations and the two constant directions}\label{sec:interior}
The construction of Sections~\ref{sec:face}--\ref{sec:ternary} puts
zero on a face. We now put it in the interior. This change forces both
directions of a nonnegative product to be positive. We will use their
constant values to decide all sufficiently late ranks.

Start afresh with $k\ge2$, $r=k+1$, and an integral $n\times k$
matrix $Y$. Its rows $y_i\tr$ generate $\Z^k$, and zero lies in the
interior of their convex hull. Take a nonsingular symmetric integral
$k\times k$ matrix $G$. Write
\[
 C=[\1\ Y],\qquad X_N=NJ+YGY\tr,\qquad
 L=\langle y_i-y_j\rangle_{\Z},\qquad d=[\Z^k:L].
\]
We call $d$ the difference-lattice index. The matrix $C$ has full column
rank. Hence $X_N=C\,\operatorname{diag}(N,G)C\tr$ has rank $r$ for every
positive $N$. We use $\rk$ only in the entrywise nonnegative domain.

The quotient by the difference lattice is cyclic, generated by the
common image of all $y_i$. Hence there is a column $\alpha$ modulo $d$
with $Y\alpha=\1\pmod d$. Also there is an integral, possibly signed,
column $w$ with $Y\tr w=0$ and $\1\tr w=d$. Indeed $dy_1$ is an integral
sum of differences. Separately, the interior condition gives a strictly
positive rational combination of all points with mean zero.

\begin{lemma}[Constant directions]\label{lem:dir}
For a nonnegative integral product $X_N=AB$ of width $r$ there are positive primitive integral columns
$s,t$ and positive integers $u,v$ such that
\[
 As=u\1,\quad t\tr B=v\1\tr,\quad h=t\tr s\ge r,\quad
 uv=hN,\quad u,v\mid dN,\quad h\mid du,dv,\quad h\mid d^2|\det G|.
\]
If the points are distinct and $n>r$ then $u,v>1$.
\end{lemma}
\begin{proof}
Apply the positive combination to the columns and rows of $X_N$.
Since both factors have rank $r$ and are nonnegative, the corresponding
averages of the columns of $B$ and rows of $A$ are strictly positive.
Normalize their directions to $s,t$ and obtain the first two equations.
The averages are $(N/u)s$ and $(N/v)t\tr$. Pairing gives $uv=hN$.
The signed combination $w$ now gives $Bw=(dN/u)s$ and
$w\tr A=(dN/v)t\tr$ by uniqueness. Primitivity proves the divisibilities,
including $du/h=dN/v$ and $dv/h=dN/u$.

Subtract any fixed row of $A$ from the others and do the same for the
corresponding column of $B$. Take any $k$ differences on each side.
Their signed maximal minors are integral multiples of $s$ and $t$,
respectively, including zero for deficient rank. By Cauchy--Binet, $h$
divides each product of two corresponding point determinants times
$\det G$. The gcd of the point determinants is $d$ by the lattice index
formula. Taking the two selections independently gives the last assertion.
For distinct points with $n>r$, if $u=1$, each row of $A$ is a coordinate row. There are fewer than $n$,
whereas $X_N$ has distinct rows by the rank of $YG$. Transpose for $v$.
\end{proof}

\subsection*{Signed products}
For the rest of this section and the next suppose $|\det G|=1$.
Choose an integral lift of $\alpha$ above. We have
$L=\ker(\alpha\tr\bmod d)$, since this kernel has index $d$ and
contains $L$. Put
\[
 \phi(z)=\alpha\tr G^{-1}z,\qquad c_G=\phi(\alpha),\qquad
 \Delta_N=\gcd(d,1+c_G N).
\]
These congruences are independent of the lift since the points generate
$\Z^k$. The index is taken in the lattice generated by the points. Their
\emph{differences} need not generate this lattice.

Consider integral products $X_N=AB$ of width $r$ with signs allowed.
Identify $(A,B)$ and $(AU,U^{-1}B)$ for $U\in\GL_r(\Z)$.
Let $u,v$ be the least positive integers with $As=u\1$ and
$t\tr B=v\1\tr$ for integral $s,t$. They exist since the two rational
spaces contain the constant directions. Minimality makes $s,t$ primitive.
Set $h=t\tr s$. The numbers $h,u,v$ are invariant under a change of basis.

\begin{theorem}[Signed classes]\label{thm:signed}
The classes are in bijection with positive integers $a,b,P,Q$ and a
residue $j\bmod b$ satisfying
\begin{equation}\label{eq:directions}
 a,b\mid d,\quad PQ=N,\quad (P,a)=(Q,b)=1,\quad
             aQj\equiv 1+c_G N\pmod b .
\end{equation}
Here $(\,\cdot\,,\,\cdot\,)$ denotes a gcd. For each quadruple meeting
the divisibility and coprimality requirements the number of classes is
$(a,b)$ if $(a,b)\mid\Delta_N$, and zero otherwise. Moreover,
\[
        (h,u,v)=(ab,bP,aQ),\qquad h\mid d\Delta_N.
\]
The largest signed pairing is $d\Delta_N$. Nonnegative factors require
$h\ge r$.
\end{theorem}
\begin{proof}
Let $e_0=(1,0,\ldots,0)\tr\in\Q^{1+k}$. In the coordinates of $C$ each
class corresponds to one lattice
\[
 \langle (N,Gy_i)\rangle_{\Z}\ \subseteq\ \Lambda\
 \subseteq\ \{(x,z)\in\Q^{1+k}: x\1+Yz\in\Z^n\}.
\]
Indeed the columns of $A$ in those coordinates form a basis of
$\Lambda$. Conversely a basis gives $A$ and the unique coordinates $B$
of the left generators. The outer lattice has the description
\[
                dx\in\Z,\qquad z+x\alpha\in\Z^k .
\]
For necessity apply the signed weights $w$ above and then use
$Y\alpha\equiv\1\bmod d$ and the integral span of the points.
Substitution gives sufficiency.

The projection of $\Lambda$ to its first coordinate is $(P/a)\Z$ in
lowest terms. Thus $a\mid d$ and $P\mid N$. Put $Q=N/P$. The lattice
$H=\{z:(0,z)\in\Lambda\}$ lies between $GL$ and $\Z^k$. The quotient
$\Z^k/GL$ is cyclic of order $d$, with quotient map $\phi\bmod d$.
Hence $H=\ker(\phi\bmod b)$ for a unique $b\mid d$.

Take a lift $(P/a,\beta)$ of the generator, with
$\beta=z-P\alpha/a$ for integral $z$. Together with $(0,H)$ it generates
$\Lambda$. The choice of $z$ matters precisely through $j=\phi(z)\bmod b$.
Every residue is available before checking the left inclusion. That
inclusion requires
\[
          Gy_i-aQ\beta\in H
             \quad\Longleftrightarrow\quad aQj\equiv1+c_GN\pmod b.
\]
It forces $(Q,b)=1$, since a common prime would divide $N$.
This proves the bijection and the count by the elementary congruence
criterion.

The order of $\beta$ modulo $\Z^k$ is $a$ by $(P,a)=1$ and the
primitivity of $\alpha$ modulo $a$. Also
$Q\phi(a\beta)\equiv1\bmod b$, so the order of $a\beta$ modulo $H$
is $b$. Thus the order of $\beta$ modulo $H$ is $ab$. The least
positive axial vector is $bP e_0$, whose coordinates in the lattice
basis are $s$. The functional $(x,z)\mapsto ax/P$ is primitive on
$\Lambda$ and takes value $aQ$ on every left generator. Its coordinates
supply $t$. The generators span the rational space, so any functional
constant on them is proportional to this one. Hence $v=aQ$ and $h=ab$.

Now $ab=\operatorname{lcm}(a,b)(a,b)$ divides $d\Delta_N$. Equality
is attained by $a=d$, $b=\Delta_N$, $P=1$, $Q=N$, since
$(N,\Delta_N)=1$. Lemma~\ref{lem:dir} gives the assertion on signs.
\end{proof}

\begin{remark}\label{rem:group}
Modulo $(0,GL)$ the outer lattice has coordinates
$(dx,\phi(z+x\alpha)\bmod d)$, identifying it with $\Z\oplus\Z/d\Z$.
The left lattice maps to the subgroup generated by $(dN,1+c_GN)$.
The two relations $(0,d)$ and $(dN,1+c_GN)$ give Smith invariants
$\Delta_N,d^2N/\Delta_N$. For integral matrix divisors up to basis change, see
\cite{Bhowmik}. Explicit subgroup representations for products of
two cyclic groups appear in \cite[Theorem 1]{HHTW} and
\cite[Theorem 3.1]{Toth}. The use of
\eqref{eq:directions} here is to retain the two constant values and
their pairing when testing nonnegativity.
\end{remark}

\section{Comparing rank sequences}\label{sec:compare}
Theorem 9.1 and Corollary 12.3 of \cite{I} already restrict the
growth of the departures of one sequence from its periodic approximation
in the symmetric interior case. The finite tests in \cite[\S9]{I}
and the local transpositions in \cite[Lemma 12.1]{I} also provide a
qualitative approach to their shape. Here we give explicit moduli,
a restriction on the possible power families and a computable threshold.
This information permits comparison even when leading terms coincide.
Here and in Appendix~\ref{sec:tables}, effectiveness means that the stated
procedures terminate. We give no bound on their running time.

Keep the hypotheses of Theorem~\ref{thm:signed}. Write $R(N)=\rk X_N$
and define the periodic function
\[
 F(N)=\begin{cases}r&d\Delta_N\ge r,\\r+1&d\Delta_N<r.\end{cases}
\]
Here a departure means $R(N)\ne F(N)$. This differs from exceptionality
when $F(N)=r+1$. We call attainment of width $r$ a success.

\begin{theorem}[Effective description]\label{thm:description}
Beyond a computable threshold, $R$ takes values in $\{r,r+1\}$.
All departures have $F(N)=r$ and $R(N)=r+1$. They form a computable
finite union of families
\begin{align*}
 &f p &&(p\text{ prime},\ p\equiv j\bmod d,\ (j,d)=1),\\
 &f\ell^e &&(\ell\mid d\text{ prime},\ \ell\nmid f,\
     e\equiv i\bmod M_\ell).
\end{align*}
Here $f$ is a fixed positive integer in each family.
Put $d'=d/\ell^{v_\ell(d)}$ and let $M_\ell$ be the multiplicative
order of $\ell$ modulo $d'$, with order one for modulus one.
A power family requires $d'\Delta_N<r\le d\Delta_N$ on that class.
In particular $d'<r$.
\end{theorem}
\begin{proof}
Factor $YGY\tr$ over the integers at width $k$. Add fixed constants to
the columns of the first factor and rows of the second to make both
nonnegative. The difference between $X_N$ and this new product has
entries $N+x_i+z_j$ with fixed integers $x_i,z_j$. Separate
$x_i-\min x$ from the remainder. For $N+\min x+\min z\ge0$ this
is a sum of two nonnegative integral outer products, giving width $r+1$.
Theorem~\ref{thm:signed} forces the higher rank if $d\Delta_N<r$.

\emph{When both sides are large.}
For a signed class with $h\ge r$ one can put $s,t$ simultaneously in
positive coordinates~\cite[Lemma 3.2]{I}. Indeed take the primitive
functional as first coordinate and write the vector as $(h,z)$.
By unimodular operations on the tail reduce to $(h,g,0,\ldots)$ with
$(h,g)=1$. Add a B\'ezout combination of the first two entries to the
third to make it one. Use this one to make every other tail entry one.
Subtract the sum of the tail from the first entry. The vector now starts
with $h-r+1>0$ and the functional has all entries one.

Fix $a,b$ with $ab\ge r$ and the positive representatives $P_0\bmod a$,
$Q_0\bmod b$ in $[1,a]$, $[1,b]$. Solvability of \eqref{eq:directions}
depends only on these residues, because the gcds with $a,b$ and
$PQ\bmod(a,b)$ are fixed. The solution residue $j$ itself may change.
If soluble, choose one signed product $A_0B_0$ for the representatives,
with both directions positive. For $P=P_0+ia$, $Q=Q_0+jb$ we have
\[
       (A_0+i\1 t\tr)(B_0+j s\1\tr)=X_{PQ}.
\]
Here $i,j$ are nonnegative shift counts. Both factors are nonnegative
for sufficiently large $i,j$. Finite enumeration gives an effective
$T\ge2$ such that all soluble data with $ab\ge r$ and $P,Q\ge T$
give width $r$.

\emph{Splitting the parameter.}
Suppose $N=PQ$, $\gcd(P,Q,d)=1$ and $d\Delta_N\ge r$. Put
$\delta=\Delta_N$. Write $d/\delta=DE$ by placing the full prime-power
parts at primes of $P$ in $D$, those at primes of $Q$ in $E$, and
assigning the rest arbitrarily, with $(D,E)=1$. Set $a=\delta E$,
$b=\delta D$. Since $(\delta,N)=1$, \eqref{eq:directions} is soluble
and $ab=d\delta$. Thus both $P,Q\ge T$ suffice.

Group the factors of $N$ as follows. For each prime dividing $d$ keep
its full power in $N$ together. Leave each occurrence of every other
prime separate. For $N\ge T^3$, if every group is smaller than $T$,
accumulate groups until their product first reaches $T$. It is smaller
than $T^2$, so both sides are large enough. If one group is at least
$T$, use it alone unless its complement $f$ is smaller than $T$.
This leaves precisely the two candidate shapes with $1\le f<T$.

\emph{A fixed small side.}
Fix $P,a,b$ and let $Q$ grow in one residue modulo $b$.
Any nonnegative product with these data has $As=bP\1$ with positive
$s$ and $s_i\le ab$. Enumerate such $s$ and all nonnegative full-rank
integer $A$ with entries at most $bP$. With $Q_0$ the positive
representative solve
\[
       AB_0=X_{PQ_0},\qquad B(Q_0+jb)=B_0+j s\1\tr.
\]
Full column rank gives uniqueness where consistent. The displayed
increment can also be subtracted, so inconsistency or nonintegrality
cannot disappear. Otherwise a computable $j$ makes $B$ nonnegative.
A product found in this way certifies success regardless of its actual
primitive data. Conversely the search includes every product with the
specified data. The transpose exchanges $a,b$ and $P,Q$ since
$u/h=P/a$ and $v/h=Q/b$ are reduced.

\emph{Prime families.}
For $N=fp$ with $p>\max(d,T)$ prime, one side of every split divides $f$.
Place that side first. For fixed $p\bmod d$ and $P\mid f$ the residue
of $Q=(f/P)p$ is fixed modulo every $b\mid d$. The fixed-side test now
decides the entire tail in each class.

\emph{Power families.}
For $N=f\ell^e$, $e\ge1$, the number $\Delta_N$ is prime to $\ell$
and constant on each indicated class of exponents. If $d'\Delta_N\ge r$,
use the splitting argument with divisors of $d'$ instead of $d$, taking
$P=\ell^{\lfloor e/2\rfloor}$ and $Q=N/P$. Since $\ell\nmid d'$,
we have $\gcd(P,d')=1$ and hence $\gcd(P,Q,d')=1$. These are legitimate data
in \eqref{eq:directions} since $\gcd(d',1+c_GN)=\Delta_N$.
If $d'\Delta_N<r$, every success requires $\ell\mid ab$, since otherwise
$ab\mid d'\Delta_N$. The prime divides exactly one of $a,b$.
Orient it into $a$. Now $P\mid f$, $b\mid d'$ and
$Q=(f/P)\ell^e$ is fixed modulo $b$ on the class. The fixed-side test
applies and supplies the required threshold.
\end{proof}

\begin{theorem}[Eventual agreement]\label{thm:compare}
Given two inputs of Theorem~\ref{thm:signed} with the same parameter $N$,
one can decide whether their nonnegative integer ranks eventually agree.
If so, one can return the last disagreement in the common domain, if any.
Otherwise the number of disagreements through $x$ is asymptotic to one of
\[
          \eta x,\qquad C x/\log x,\qquad C\log x
\]
with positive computable leading constant. Different dimensions and
indices are allowed. These are termination statements.
\end{theorem}
\begin{proof}
Compare the functions $F$ modulo the least common multiple $D_0$ of
the indices. If they differ, the proportion of differing residues gives
$\eta$, since the two departure sets have density zero by
Theorem~\ref{thm:description} and the prime number theorem.

If they agree, refine the prime families to reduced classes modulo
$D_0$ after discarding the finitely many primes dividing $D_0$.
Refine power families at each base to common periods. Remove duplicates
before taking the symmetric difference. Beyond an effective cutoff,
two prime families can intersect only with identical cofactors, as their
variable primes exceed all cofactors. Power families with distinct bases
have bounded intersection by comparing valuations. A sufficiently
large variable prime divides no fixed cofactor or fixed base. At the
same base the normalized cofactor is unique. Thus after refinement the
remaining families are disjoint on a computable tail. On equal
periodic values a departure raises the value by exactly one, so
this symmetric difference is exactly the disagreement set there.

Each surviving prime class contributes $1/(f\varphi(D_0))$ to the
coefficient of $x/\log x$ by the prime number theorem in arithmetic
progressions~\cite[\S11.3]{MV}. If only power families survive, each
refined exponent class of period $M$ contributes $1/(M\log\ell)$ to
the coefficient of $\log x$. If none survive, check the finite prefix.
After removing zero summands from a nonnegative integral product,
each factor entry is at most the largest entry of the product.
Trying all widths up to the order therefore suffices at each fixed $N$.
\end{proof}

\begin{corollary}\label{cor:power}
Suppose $d=\ell^\nu\ge r$ for a prime $\ell$, with $n>r$ distinct
points. Every admissible positive power of $\ell$ is exceptional.
For $N$ divisible by $\ell$, a product of width $r$ propagates to
every positive multiple of $N$. Consequently the eventual exceptional
cofactors at $\ell$ form a finite divisor-closed set containing one.
\end{corollary}
\begin{proof}
Suppose $\ell\mid N$. Then $\Delta_N=\gcd(d,1+c_GN)=1$ since
$d$ is a power of $\ell$. In \eqref{eq:directions} the divisors $a,b$ of
$d$ are coprime, and $ab\ge r$. Transpose to put $b=1$. Then $u=P>1$
and $\ell\nmid P$, which excludes a pure power. Adding $j s\1\tr$ to
$B$ increases the parameter by $jP$, so every multiple is attained.
The power families in Theorem~\ref{thm:description} have period one
and bounded cofactors. A fixed multiple
of a varying prime cannot contain arbitrarily large powers of $\ell$. The divisibility
assertion follows by contraposition.
\end{proof}

\section{Classifying the products in a rank-three comparison}\label{sec:oneentry}
A single negative entry can already arise at rank two.
As a consequence of \cite[Proposition 11.4]{I}, take
$u=(-1,1,3)\tr$, $v=(-1,1,5)\tr$ and $N=4p$ for a prime $p\ge5$.
For $w=u,v$ the matrix $NJ+ww\tr$ has a signed product with rows
$((p+w_i)/2,(p-w_i)/2)$ and columns $(4+w_j,4-w_j)\tr$.
The map $I+e_3(e_2-e_1)\tr$ fixes $\1$ and takes $u$ to $v$.
The transported product has a single negative entry $-1$.
The criterion in \cite{I} rules out all nonnegative width-two products
for $v$, since $4p$ has no odd divisor with both factors at least five.
Below we determine every nonnegative width-three product for the first
of two planar configurations, including both thresholds.

Start with three points $(1,0),(0,1),(-2,-2)$ in the plane. Choose a fourth point in one of two ways. Let $Y_C$ and $Y_D$ have these points as rows, in order, with
\[
 y_{C,4}=(2,4),\qquad y_{D,4}=(3,3),\qquad
 X_L(N)=NJ_4+Y_LY_L\tr\quad(L=C,D).
\]

\begin{theorem}\label{thm:oneentry}
Let $p\ge7$ be prime with $p\equiv2\bmod5$ and put $N=5p$. Both matrices have ordinary rank three. For $p=7,17$, both have nonnegative integer rank four. For every such prime $p\ge37$,
\[
                 \rk X_C(5p)=3,\qquad \rk X_D(5p)=4.
\]
In the latter range $X_D(5p)$ admits an integer product of width three with exactly one negative entry across both factors. That entry is $-1$.
Up to inner permutations and transposition, the numbers of
nonnegative width-three products for C are zero for $p=7,17$,
one for $p=37,47$ and two for $p\ge67$.
\end{theorem}

Put $U=I_4+e_4(e_1-e_2)\tr$. This integral matrix has determinant one, fixes the all-ones vector and satisfies $UY_C=Y_D$. Consequently
\[
 X_D(N)=U X_C(N)U\tr,\qquad (A,B)\longmapsto (UA,BU\tr)
\]
gives a bijection of signed integral products at every width and shift. It preserves equations of the form $As=u\1$ and $t\tr B=v\1\tr$. Dirichlet's theorem then gives infinitely many parameters at which the nonnegative integer ranks differ.

\begin{proof}
In each configuration the first three points have positive weights
$(2,2,1)$ with zero weighted sum and difference determinant five.
The last point is an integral affine combination of these three.
Thus $d=5$ and the hypotheses of Theorem~\ref{thm:signed} hold.
Write $X=X_L(5p)$ and suppose $X=AB$ has width three over $\N$.
Here $\Delta_{5p}=1$, so $h=5$. After transposition we have
$a=5,b=1$. Hence $u=P>1$ is coprime to five and divides $5p$,
giving $u=p$, $v=25$. Taking $w=(2,2,1,0)\tr$ gives $Bw=25s$.

Write $B=[x\ y\ z\ b]$ in columns. Then $2x+2y+z=25s$, so $z+s$ is even. Modulo five, $\im B\subseteq t^\perp$ and $\operatorname{rank}(AB)=2$. Thus $A$ is injective on this two-dimensional plane. Also $z+s\in t^\perp\bmod5$, since $t\tr(z+s)=25+5=30$. The third column of $X$ is congruent to $-2\1$ since every point has coordinate sum $1\bmod5$. Thus
\[
                   A(z+s)\equiv(p-2)\1\equiv0\pmod5.
\]
So every entry of $z+s$ is a positive multiple of ten. Their weighted sum with weights $t_i\ge1$ is exactly 30. Therefore
\[
              t=\1,\quad z=10\1-s,\quad x+y=13s-5\1,\quad \1\tr s=5.
\]
\emph{For D}, the fourth column satisfies $b=x+y-z=14s-15\1$ by the affine relation on the points and full column rank of $A$. Some $s_i=1$ since three positive integers sum to five. This forces $b_i=-1$, a contradiction. The trivial width-four product now gives rank four.

For C the fourth column obeys $b=2y-z$. Write $g_i$ for the coordinate sum of point $i$, so $(g_i)=(1,1,-4,6)$. Adding the first two columns of $X$ and using $x+y=13s-5\1$ gives
\[
                        (A\1)_i=(3p-g_i)/5.
\]
Up to permutation $s$ is $(1,1,3)\tr$ or $(1,2,2)\tr$. The first choice would make $A(s-\1)$ even entrywise, whereas its first entry is $(2p+1)/5$, an odd integer.

Take $s=(1,2,2)\tr$. Write row $i$ of $A$ as $(L_i,M_i,R_i)$. The two sums $As$ and $A\1$ give
\[
             L_i=(p-2g_i)/5,\qquad M_i+R_i=(2p+g_i)/5.
\]
Rows one and two have equal first entries and equal sums. Their dot products with $y$ differ by one, so $(M_2-M_1)(y_2-y_3)=1$. Permute the last two inner coordinates so $y_2=y_3+1$. As $y_1+y_2+y_3=25$, $y_1$ is even. Now $2y_1\ge z_1=9$ and $y_1\le x_1+y_1=8$. This leaves $y_1=6$ or $8$, and determines all of $B$.

\emph{The two products.}
For each row of the display, $A_q B_q=X_C(5q)$ by multiplication.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
q & A_q & B_q\\ \midrule
32 &
\begin{pmatrix}6&7&6\\6&8&5\\8&2&10\\4&14&0\end{pmatrix}&
\begin{pmatrix}2&6&9&3\\11&10&8&12\\12&9&8&10\end{pmatrix}\\[25pt]
62 &
\begin{pmatrix}12&14&11\\12&15&10\\14&4&20\\10&26&0\end{pmatrix}&
\begin{pmatrix}0&8&9&7\\12&9&8&10\\13&8&8&8\end{pmatrix}\\[23pt]
\bottomrule
\end{array}
\]
The column sums of $B_q$ are 25. Thus the unique left factor for that $B_q$ is
\[
              A_q+\frac{p-q}{5}J_{4\times3}.
\]
Uniqueness follows from full row rank of $B_q$. Each displayed left factor has minimum zero, so its shift is nonnegative exactly for $p\ge q$. Both choices have $u=p$, $v=25$. Transposition exchanges these unequal values, and the two right factors are distinct even up to row permutations. This proves the class counts.

Finally $UA_q$ has last row $(4,13,1)$ or $(10,25,1)$, and $U$ preserves the shift. Both $B_qU\tr$ have last column $(-1,13,13)\tr$ and keep all earlier columns. This proves the assertion about a single entry. 
\end{proof}

\begin{remark}
Both configurations have $F=3$. The prime class in
Theorem~\ref{thm:oneentry} forces disagreement of order $x/\log x$
by Theorem~\ref{thm:compare}. In contrast, replacing the four points
of D by $(1,0),(0,1),(-1,-1),(0,0)$ gives $d=1$ and $F=4$,
so the disagreement with C has density one.
\end{remark}

\section{Rigidity at index five}\label{sec:prime}
Return to the hypotheses of Lemma~\ref{lem:dir} with distinct points.
We allow a symmetric integral $G$ with any determinant prime to five.
Here $L$ will denote a matrix of coefficients. Write $\F_5$ for the field of five elements.

\begin{theorem}[Prime classes at index five]\label{thm:main}
Let $k=2$, $d=5$, $5\nmid\det G$ and $n\ge4$.
Among primes $p\nmid 5\det G$ with $\rk X_p=3$, at most three nonzero
residue classes modulo five occur. If $n\ge5$, at most one occurs.
If three occur, the four points form a parallelogram. The bound three
is attained, even for $G=I_2$.
\end{theorem}

Consequently at least one entire reduced class of sufficiently large
primes is exceptional. Dirichlet's theorem gives infinitely many such
primes. This rules out a tail consisting only of powers of five.

\begin{proof}
Over $\F_5$ we have
\[
 X_p=Y(G+p\alpha\alpha\tr)Y\tr,\qquad
 \det(G+p\alpha\alpha\tr)=\det G\,(1+p\alpha\tr G^{-1}\alpha).
\]
Call a class regular when this determinant is nonzero. There is at most
one other class. For a regular prime the rank modulo five is two. Since
$h\mid 25|\det G|$, $p\nmid h$. Thus one of $u,v$ is divisible by $p$
and the other, being a divisor of $5p$ greater than one, is five.
Transpose to put $v=5$. If $u=5p$, then $h=25$ and modulo five
$\im B\subseteq t^\perp$ while $A$ kills the nonzero $s\in t^\perp$.
This would give rank at most one. We have proved
\begin{equation}\label{eq:prime}
 u=p,\quad v=h=5,\quad B=s\1\tr+LY\tr,\quad AL=YG,\quad t\tr L=0 .
\end{equation}
Indeed $B$ has the row space of $X_p$ and the weighted average $s$.
The matrix $L$ is integral because the $y_i$ generate $\Z^2$.

\emph{Two possible shapes.}
Permute the three inner coordinates to have $t_1\le t_2\le t_3$.
From $t\tr s=5$ the possible triples are
$(1,1,1),(1,1,2),(1,1,3),(1,2,2)$.
Write a column of $B$ as $(5-t_2x-t_3y,x,y)\tr$.
The projected points $(x,y)$ are distinct and affinely span the plane.
Modulo five the row space of $B$ equals that of $X_p$, since both
have rank two. This space contains $\1\tr$, as $Y\alpha=\1$.
The first row of $B$ is a combination of the other two modulo five.
Consequently all projected columns obey one equation
\[
 ax+by\equiv1\pmod5,\qquad x,y\ge0,\quad t_2x+t_3y\le5.
\]
First enlarge to $x+y\le5$. If $a=0$, $b=0$ or $a=b$, all solutions
are collinear over $\Q$ or there are none. Otherwise the coefficient
triple $(0,a,b)$ has distinct entries. Permuting the coordinates
$(5-x-y,x,y)$ and adding a constant to all coefficients preserves the
problem. There are two orbits of three-element subsets of $\F_5$ under
translation, according to whether the two missing residues differ by
$\pm1$ or $\pm2$. Substitution gives the complete lists
\[
\begin{array}{ccc}
\toprule
 & (a,b)&\text{ordered points in the projection}\\
\midrule
\mathcal A&(2,1)&(1,4),\ (2,2),\ (3,0),\ (0,1)\\
\mathcal B&(3,2)&(1,4),\ (3,1),\ (0,3),\ (2,0)\\
\bottomrule
\end{array}
\]
In the triples $(5-x-y,x,y)$ on either list, each coordinate reaches
at least three somewhere on the list. A weight greater than one would
therefore delete at least one point. Thus $t=\1$, $n=4$, and after
permutation the full list is either $\mathcal A$ or $\mathcal B$.

\emph{How many primes can use one shape?}
Write the projected columns as $z_i=\sigma+M y_i$ using the last two
coordinates of $s,L$. Both lists contain a triangle of absolute
difference determinant five. Its preimage has determinant divisible by
five, so $|\det M|=1$. Put $D=M^{-1}\sigma\pmod5$. Then $LD\equiv s\pmod5$
because both sides have coordinate sum zero modulo five. Equation
\eqref{eq:prime} gives $YGD\equiv p\1\pmod5$. Since $Y$ has rank two modulo five,
\begin{equation}\label{eq:line}
                  D=pG^{-1}\alpha\pmod5.
\end{equation}
Distinct regular prime classes require distinct points on one fixed
line through zero.

The two shapes are affinely distinct. The first has a midpoint and
the second is a parallelogram. Fix one embedding $z_i=\sigma+M y_i$.
Every other embedding into the same ordered set, allowing a permutation
of the points, is obtained by an integral affine automorphism
$F(z)=Tz+b$ of that set. Its new vector $D$ is
\[
                 D_F=D+M^{-1}T^{-1}b\pmod5.
\]
For $\mathcal A$ the midpoint and the point off its line must be fixed.
The only possible nonidentity map exchanges the endpoints. Its first
linear row is $(3/5,4/5)$, excluding integrality. Thus at most one
regular class occurs in this case.

For $\mathcal B$ use the ordered list above. The opposite pairs are
$14$ and $23$. The eight permutations preserving them are determined by
the first image and the choice of the next adjacent image. The table
lists the four integral maps. The other four are their compositions
with the exchange of vertices 2 and 3, whose linear part has first row
$(-7/5,-3/5)$. Composition with a unimodular integral affine map
cannot repair that failure of integrality.
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\toprule
 F(1)F(2)F(3)F(4)& T & b & T^{-1}b\bmod5\\
\midrule
1234&I&(0,0)&(0,0)\\
2413&U&(-2,7)&(0,3)\\
3142&-U&(5,-3)&(2,3)\\
4321&-I&(3,4)&(2,1)\\
\bottomrule
\end{array}
\qquad U=\bvec{1&1\\-2&-1}.
\]
No three offsets in the last column are collinear over $\F_5$. Each
first coordinate occurs twice, with distinct second coordinates.
Translation and an invertible linear transformation preserve this
property. Thus the line in \eqref{eq:line} allows at most two regular
classes. Adding the possible singular class proves the bounds.

\emph{Sharpness.}
Use the four points $(1,0),(0,1),(-1,-3),(2,4)$ with $G=I_2$. The first three have positive
weights $(1,3,1)$ summing to five, and the fourth is the sum of the
first two minus the third. The index is five and $N\ge14$ is admissible.
For each row of the table, $A B=X_N$ and $t\tr B=5\1\tr$.
{\small
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
\toprule
N & t\tr & A & B \\
\midrule
31 &(1,1,1)&\bvec{6&6&7\\5&6&8\\10&7&0\\1&5&15}&
\bvec{3&0&2&1\\0&4&3&1\\2&1&0&3}\\[2.8em]
22 &(1,1,2)&\bvec{4&5&8\\6&5&7\\0&2&15\\10&8&0}&
\bvec{0&1&0&1\\3&2&1&4\\1&1&2&0}\\[2.8em]
38 &(1,1,1)&\bvec{7&8&8\\6&8&9\\13&6&3\\0&10&14}&
\bvec{1&2&3&0\\4&0&1&3\\0&3&1&2}\\
\bottomrule
\end{array}
\]}
Replacing $A$ by $A+j\1 t\tr$ covers $N+5j$ for every $j\ge0$.
Thus the classes $1,2,3$ all contain successful primes, and class
$4$ contains none.
\end{proof}

\section{Two indices, one eventual rank sequence}\label{sec:ten}
\begin{theorem}[Minimum index for the powers of five]\label{thm:minimum}
In the setting of Section~\ref{sec:interior} with $k=2$, $n\ge4$ distinct points and $|\det G|=1$,
the least difference-lattice index giving an exceptional set eventually
equal to the powers of five is \textbf{ten}. It is attained with four
points and $G=I_2$. Specifically, put
\[
 Y=\bvec{1&0\\0&1\\-3&-6\\-2&-7},\qquad
 W=YY\tr=\bvec{1&0&-3&-2\\0&1&-6&-7\\-3&-6&45&48\\-2&-7&48&53}.
\]
For $N\ge7$ the ordinary rank is three. The nonnegative integer rank
is four precisely at the powers of five and the following 32 integers,
and is three everywhere else in this domain.
\[
\begin{gathered}
7,8,9,10,11,13,14,15,16,19,20,21,23,24,26,28,\\
29,30,31,33,34,40,41,43,46,50,53,61,73,83,103,113.
\end{gathered}
\]
In particular $114$ is the least start for this matrix.
\end{theorem}
\begin{proof}
\emph{The lower bound.}
The periodic function $F$ in Theorem~\ref{thm:description} must
be identically three, since the exceptions have density zero.
No prime family can occur, by Dirichlet's theorem. Infinitely many
powers of five must therefore belong to a power family of base five.
In particular $5\mid d$ and the part of $d$ prime to five is less
than three. Thus $d=5^a$ or $2\cdot5^a$ with $a\ge1$. The only
candidate below ten is five. Theorem~\ref{thm:main} excludes it.

\emph{Exclusion at powers of five.}
For the displayed $Y$, the first three points have positive weights
$(3,6,1)$ with weighted sum zero. The triangle has absolute difference
determinant ten and $y_4=y_1+y_3-y_2$, so $d=10$. The two coordinate
rows generate $\Z^2$. The least entry of $W$ is $-7$.

At every $N$, $X_N$ has rank two modulo two. Modulo five it has rank
two except when $N\equiv2$. Indeed $Y(1,1)\tr\equiv\1$ modulo both
primes and the inner determinant is $1+2N$. A width-three product
would give $h\mid100$. If $4\mid h$, both $u,v$ would be even since
$h\mid10u,10v$, contradicting the rank modulo two. Likewise $25\mid h$
is possible only in class 2 modulo five. Thus for $N=5^e$ the pairing is
5 or 10. Transpose so that $5\nmid u$, using the rank modulo five.
Since $1<u\mid10N$ we must have $u=2$. Now $uv=hN$ forces $h=10$.

Write $A_i$ for row $i$ of $A$. The weighted relation and the
parallelogram identity give
\[
        3A_1+6A_2+A_3=2t\tr,\qquad A_1+A_3=A_2+A_4 .
\]
The first follows from $w=(3,6,1,0)\tr$ in Lemma~\ref{lem:dir}, the
second from the full row rank of $B$. In particular $A_1$ and $A_3$
are distinct, congruent modulo two, and have dot product two with
$s>0$. Each has coordinate sum at most two. An odd coordinate would
force the two rows to coincide, since the common parity pattern
would then exhaust all but at most one unit of either sum. Thus $A_1=2e_i\tr$ and $A_3=2e_j\tr$ for $i\ne j$. The parallelogram
identity now confines all four rows to those same two coordinates,
contrary to rank three.

\emph{Thirteen initial products.}
In each row below the three triples give the first three entries
of the successive rows of $B$. Complete each row by
$b_4=b_1+b_3-b_2$. With $B'$ the leading block, use
$A=(X_{N_0})_{:,1:3}(B')^{-1}$. Define $s$ by dividing $Bw$
by the gcd of its entries. Direct multiplication gives nonnegative
integral factors, $AB=X_{N_0}$, $As=u\1$, $t\tr B=v\1\tr$ and
$t\tr s=h$. All inverses here have order three. The file
\texttt{ten.py} verifies each identity by integer arithmetic.
\[
\setlength{\arraycolsep}{4.5pt}
\begin{array}{rrrrcccl}
\toprule
N_0&u&v&h&t\tr&B'_{1,:}&B'_{2,:}&B'_{3,:}\\
\midrule
82&205&4&10&(1,1,1)&(1,0,1)&(1,3,3)&(2,1,0)\\
92&115&4&5&(1,1,1)&(0,1,2)&(1,2,1)&(3,1,1)\\
71&142&5&10&(1,1,1)&(0,2,3)&(2,3,1)&(3,0,1)\\
17&85&5&25&(1,1,1)&(0,0,2)&(2,3,2)&(3,2,1)\\
44&88&5&10&(1,1,1)&(0,1,4)&(2,3,1)&(3,1,0)\\
133&133&10&10&(1,1,1)&(1,5,7)&(4,3,0)&(5,2,3)\\
117&390&3&10&(1,1,1)&(0,2,3)&(1,0,0)&(2,1,0)\\
\midrule
55&11&50&10&(1,1,4)&(0,1,44)&(6,5,2)&(11,11,1)\\
65&13&50&10&(1,1,2)&(4,3,20)&(16,15,12)&(15,16,9)\\
135&27&50&10&(1,1,1)&(14,15,18)&(15,14,21)&(21,21,11)\\
45&9&50&10&(1,1,2)&(5,4,11)&(27,28,1)&(9,9,19)\\
75&3&250&10&(1,3,3)&(25,22,43)&(24,23,40)&(51,53,29)\\
175&7&250&10&(2,3,5)&(27,26,13)&(22,21,58)&(26,27,10)\\
\bottomrule
\end{array}
\]
For $i,j\ge0$ the product of $A+i\1t\tr$ and $B+j s\1\tr$
gives the parameter
\[
           N_0+iv+ju+ijh=(u+ih)(v+jh)/h.
\]
Consider a nonpower $N\ge114$. With $j=0$ the first two rows cover
the even integers. For odd $N$ coprime to five, the next three rows
cover residues 1, 2 and 4 modulo five. Class 3 is $3$ modulo ten,
covered from 133, with $123=117+2\cdot3$ handled separately.

For the remaining odd $N$ write $N=PQ$, with $Q\ge5$ the full power of
five and $P>1$ odd. The last six rows work whenever $P=u+10i$ and
$Q=v/10+j$. For $P$ in classes $1,3,7,9$ modulo ten the rows with
$v=50$ begin at $11,13,27,9$, respectively. The only smaller possibilities
are $P=3,7,17$. Each requires $Q\ge25$ because $N\ge114$.
The last two rows cover these possibilities. This proves the infinite tail.

\emph{The finite interval.}
For $7\le N\le113$ the modular restrictions above leave
$h\in\{5,10,25,50\}$, the last two only for $N\equiv2\pmod5$.
Transpose to make $v\le u$. Try every $v\ge2$ with $v^2\le hN$,
$uv=hN$, $u,v\mid10N$ and $h\mid10u,10v$. The inequality $v>1$ is in Lemma~\ref{lem:dir}.
Permute inner coordinates to sort the positive primitive triple $t$.
Try all $t$ with each entry at most $v$ (no row of $B$ vanishes) and all positive primitive $s$ with
$t\tr s=h$. For each pair $a,b\ge0$ of columns of weight $v$ under $t$,
the two identities $Bw=(10v/h)s$ and $a+c=b+d'$ force the remaining columns
\[
             c=(10v/h)s-3a-6b,\qquad d'=a+c-b.
\]
Discard negative columns and singular leading blocks. Solve for $A$
as in the table and test integrality, signs and the product. The leading
block is necessarily invertible since the corresponding block of $X_N$
has determinant $100N$. The program \texttt{initial.cpp} gives 74
products and 33 exclusions, including $25$. The other exclusions are
the 32 integers displayed in the statement.

\emph{A second check of 113.}
Since $113$ is prime and $h\mid100$, transposition puts $113$ in
$u$ and leaves $v\mid10$. For each $v$ enumerate the first three
columns independently, with $t$ sorted and primitive. Impose only
nonnegativity of the forced fourth column before the determinant test.
The successive counts in \texttt{ten.py} are
\[
\begin{array}{rrrrrr}
\toprule
 v&\text{triples}&d'\ge0&\text{invertible}&A\text{ integral}&A\ge0\text{ integral}\\
\midrule
 2&307&149&24&0&0\\
 5&13\,258&5\,772&3\,128&0&0\\
 10&405\,131&167\,495&129\,344&6&0\\
\bottomrule
\end{array}
\]
Thus $113$ is an exception and the start is sharp.
\end{proof}

\begin{proposition}[A second realization]\label{prop:twentyfive}
Let $Z$ have rows $(1,-19),(0,1),(-2,16),(3,-34)$ and set
$X_N=NJ+ZZ\tr$. The index is 25. For $N\ge5658$ the nonnegative
integer rank is four exactly at the powers of five and three otherwise.
The start $5658$ is least.
\end{proposition}
\begin{proof}
The first two points generate $\Z^2$. The first three have difference
determinant of absolute value 25 and positive weights $(2,22,1)$ with
weighted sum zero. The last is the first plus the second minus the
third. The minimum entry of $ZZ\tr$ is $-550$.
Corollary~\ref{cor:power} excludes every admissible power of five.

\emph{Coverage.}
The supplement gives 100 products in \texttt{index25/certificates.json}.
There is one per $q\in\{1,5,25,125,625\}$ and unit residue $j$ modulo
25. The value $p$ is the least integer congruent to $j$ at least
$5658,1132,227,46,2$, respectively, except that
$p(1,7)=5757$ and $p(125,13)=13$. The file \texttt{index25/verify.py}
checks every entry and the identities
\[
 AB=X_{pq},\qquad As=p\1,\qquad t\tr B=25q\1\tr,\qquad t\tr s=25
\]
with nonnegative factors and positive directions. Adding $i\1t\tr$ to
$A$ and $k s\1\tr$ to $B$ gives parameter $(p+25i)(q+k)$.

For a nonpower $N\ge5658$, take $Q$ to be the full power of five
dividing $N$, $P=N/Q$, $q=\min(Q,625)$ and $j=P\bmod25$.
Then $Q\ge q$ and $P\ge p(q,j)$ except at $5682,5707,5732$.
For the two even cases use instead $(P,Q,q)=(2,N/2,625)$.
For $5707$ use $(13,439,125)$. This completes the coverage.

\emph{Sharpness.}
Let $m=5657$, prime by trial division through 75. Write
\[
 ZZ\tr=YGY\tr,\qquad Y=\bvec{1&0\\0&1\\-2&-22\\3&23},\quad
 G=\bvec{362&-19\\-19&1},\quad H=G^{-1}\1=\bvec{20\\381}.
\]
Here $Y$ is obtained by a unimodular change of coordinates and
$\alpha=\1$. Since $\Delta_m=\gcd(25,1+401m)=1$, any nonnegative
product of width three has $h=5$ or 25. In
Theorem~\ref{thm:signed} orient so $b=1$. Then $u=m$ since $u>1$,
and $v=h$.

The row space and the mean at zero give $B=s\1\tr+LY\tr$, with
$L$ integral by the first two points. Thus $AL=YG$ and $t\tr L=0$.
Let $M$ consist of the first two rows of $A$ followed by $t\tr$,
and put $R=[s\ L]$. Then
\[
 MR=\begin{pmatrix}m&362&-19\\m&-19&1\\h&0&0\end{pmatrix},
 \qquad |\det M\det R|=h .
\]
The cross product of the columns of $L$ is a nonzero integral multiple
of $t$, so $|\det R|\ge h$. Hence that cross product is $\pm t$ and
$M$ is unimodular. Since $M(s-mLH)=(0,0,h)\tr$, each row $(c,x,y)$
of $R$ satisfies $c\equiv m(20x+381y)\pmod h$. Its entries in $B$ are
\[
               c+x,\quad c+y,\quad c-2x-22y,\quad c+3x+23y.
\]
In particular $-c\le y\le3c/22$ and $c\equiv2y\pmod5$, excluding
$c=1,2$. Thus $h=25$ and $c\le19$. At $c=3$ we have $y=-1$,
$7\le x\le12$ and $x\equiv3\pmod5$, forcing $x=8$.

Rank and $t\tr L=0$ require some positive $y$. It is one or two.
At two the bounds and congruence force $c=19$, leaving two identical
rows with $c=3$. At one we have $c\ge12$. Thus just one row has
positive $y$ and its weight in $t$ is one, since $12+12+3>25$. The other two $y$ values
are $-1$ with weight one, and zero. In the zero row $|x|=1$ by the
component of the cross product corresponding to the positive row.
Here $c\equiv15x\pmod{25}$ and $c\le10$, forcing $(10,-1,0)$.
Since $3+10+12=25$, all weights equal one. The rows of $R$ are
$(3,8,-1),(10,-1,0),(12,-7,1)$ up to order. The fourth row of
$AR=[m\1\ YG]$ then forces $(407,-4,373)$ in $A$, a contradiction.
\end{proof}

The examples of indices ten and 25 therefore agree from $5658$ onward
and disagree at $5657$. In contrast, either of them and the example
of Section~\ref{sec:29} disagree at the powers of five and 29 on a
common tail. Their disagreement count is
$(1/\log5+1/\log29)\log x+O(1)$. This realizes the third scale of
Theorem~\ref{thm:compare}.

\section{Conclusions and questions for further work}
The exceptional set records which shifts require an extra column in
a nonnegative integer factorization. Its leading growth term alone
can miss infinitely many such shifts. The comparison theorem instead
tests eventual agreement and, when the sequences eventually agree,
locates their last difference if one exists.

\subsection*{What the observed process leaves undetermined}
For the stationary chains in Theorem~\ref{thm:sensors}(ii), let
$Z_1,\ldots,Z_t$ denote the reported symbols. Equality of their word
laws implies equality of the block entropies $H(Z_1,\ldots,Z_t)$
for every $t$, hence also of the observed entropy rates. The same
data, even supplemented by the spectrum, leave a one-message gap
in the minimum alphabet size for exact simulation of a full transition.

The six-state example isolates the effect of randomness. With nine
equiprobable outcomes at the encoder and twenty at the decoder, the
two minima are three and four. Increasing the decoder's allowance to
sixty outcomes makes both minima three without changing either chain.
The observer sees only the pooled symbols, whereas the simulator must
sample the next individual state from every starting state. This
distinction matters when interpreting the gap. It concerns a single
use of the simulator with specified random draws, and gives no lower
bound on the bit rate for coding a long observed record.

\subsection*{Open questions}
Theorem~\ref{thm:compare} gives an effective comparison under the
interior, lattice and unimodularity assumptions. Can the same three
disagreement scales be proved for other integral symmetric forms?
Which disagreement scales occur when zero lies on a proper face?

Which primes can have their powers as the entire eventual exceptional
set at order four? The examples at three, five and 29 give different
starts and geometries. For how many primes is there a planar interior
example whose difference-lattice index equals the prime itself?
When the index is fixed, what is the least possible start?

Theorem~\ref{thm:rays} confines the dependence on the last point to
finitely many sequences on the supported set. Which vectors of
coefficients $(\alpha_z)$ in Corollary~\ref{cor:corr} are attainable?
At complementary modulus three, can one classify all last points
beyond subsets without enumerating the matrices of
Corollary~\ref{cor:ternary}? Which subset sizes and multiplicities
occur at larger complementary moduli? Beyond the
supported integers, which fixed coprime cofactors can occur at the
least order?

For the two explicit order-32 perturbations, the least starts remain
unknown. Can one prove their optimality with a small set of certificates,
as in Proposition~\ref{prop:439}?

In Appendix~\ref{sec:observations}, three pooled states suffice for a
gap of one message. Within the same class of positive symmetric
matrices, can the gap grow without bound with the order, if the two
chains have the same observed law and spectrum and use the same
draw sizes within each pair? Require both simulations to be feasible.

\appendix
\section{Constructing the entire table}\label{sec:tables}
The counting proof in \cite[Section 9]{I} retains finitely many minimal
pairs of constants. Existence of the minimal pairs does not tell us when
a search for them has finished. For strict interior configurations the
following argument supplies a stopping rule. Its cost may be large.

\begin{theorem}[Effective table]\label{thm:table}
Let $W$ be any integral matrix of rank $r-1\ge1$, possibly rectangular.
Suppose $\lambda\tr W=0$ and $W\mu=0$ for strictly positive rational
vectors $\lambda,\mu$ of coordinate sum one. There is a terminating
procedure producing all minimal triples $(h,p,q)$ such that, for
$N\ge1$ and $X_N=NJ+W\ge0$,
\[
 \rk X_N=r\quad\Longleftrightarrow\quad
 hN=(p+ih)(q+jh)\quad\text{for some listed triple and }i,j\in\N .
\]
Minimality is coordinatewise at fixed $h$ and fixed residues of $p,q$
modulo $h$. Each triple comes with an explicit nonnegative product.
The list may be empty. Here $p,q$ are the positive constants associated with the primitive directions in the proof.
\end{theorem}
\begin{proof}
The two null relations show that $X_N$ has rank $r$ and that its row and
column spaces contain the constant directions. As in
Lemma~\ref{lem:dir}, any width-$r$ product supplies strictly positive
primitive $s,t$, constants $As=p\1$, $t\tr B=q\1\tr$ and $h=t\tr s$
with $pq=hN$. Subtract the first row and column as in that lemma.
The mixed differences of $W$ have rank $r-1$ since the differencing
maps are injective on its column and row spaces. Choose any nonzero
minor of that size, of absolute value $\Delta$. Then $h\ge r$ and $h\mid\Delta$.
Increasing $p$ or $q$ by $h$ amounts to adding $\1t\tr$ to $A$ or
$s\1\tr$ to $B$ respectively. This proves sufficiency.

\emph{Deciding whether a residue pair occurs.}
For each such $h$ take representatives $1\le p_0,q_0\le h$ and discard
the pair unless $h\mid p_0q_0$. Put $N_* =p_0q_0/h$ and
$X_*=N_*J+W$. A product in the chosen residues can be shifted
back by subtracting the same increments. This gives an integral,
possibly signed, product $A_*B_*=X_*$ with the same primitive directions
and constants $p_0,q_0$. Conversely a signed product with these positive
directions shifts forward into the nonnegative orthant.

Enumerate the intermediate lattices
\[
 \langle\text{columns of }X_*\rangle_{\Z}\subseteq\Lambda
 \subseteq \operatorname{col}_{\Q}(X_*)\cap\Z^{\#\text{rows}} .
\]
The quotient of the outer lattices is finite. Integer row and column
operations compute it, and all its subgroups can be listed.
For each $\Lambda$ choose a basis matrix $C$ and write $X_*=CD$.
Every full-width integral product with this column lattice is of the form
$CU,U^{-1}D$ for a unimodular integral $U$. Solve uniquely
\[
 Ca=p_0\1,\qquad b\tr D=q_0\1\tr .
\]
Reject nonintegral or nonprimitive solutions and require $b\tr a=h$.
These tests are invariant under a basis change. Conversely the positive
coordinates lemma of \cite[Lemma 3.2]{I} puts this primitive vector
and primitive functional in simultaneous strictly positive coordinates
because $h\ge r$. For $r\ge3$ this was proved
in Theorem~\ref{thm:description}. For $r=2$ take the functional as
first coordinate, write the vector as $(h,z)$ and reduce $z$ to
$1,\ldots,h-1$ by a shear using $\gcd(h,z)=1$. Subtract the second
coordinate from the first to obtain the pair $(h-z,z)$ and the
functional $(1,1)$. This supplies a signed product and, by forward
shifts, one nonnegative pair $(p_*,q_*)$.

\emph{Completing the boundary of the table.}
All other minimal pairs have $p<p_*$ or $q<q_*$. For each smaller
positive $p$ in the chosen residue put $q=q_0+jh$. Enumerate the
finitely many positive primitive $s,t$ with pairing $h$ and the
nonnegative integral matrices $A$ with $As=p\1$. Every entry of $A$
is at most $p$. Require rank $r$ and solve
\[
              AB_0=W+(p q_0/h)J .
\]
Discard inconsistent, nonintegral or directionally invalid solutions,
in particular unless $t\tr B_0=q_0\1\tr$. These tests lose no later
solution because the unique possible right factor at $j$ is
$B_0+j s\1\tr$. Take the least $j\ge0$ making it nonnegative. Transpose
for the other strip. Keep only the undominated pairs. Strict positivity
is used twice, to bound the fixed side and to restore signs on the other.
\end{proof}

\clearpage
\section{Partial observations and exact simulation}\label{sec:observations}

When a report pools several states under one label, can the law of
the reported histories identify the individual transition probabilities?
If it cannot, can it still determine how many messages are needed to
simulate one transition? Lemma~\ref{lem:dir} supplies a lower bound
that can be invisible even to the full list of eigenvalues.

Let $X$ be a positive symmetric integer matrix of order $n$ with
constant row sum $D$. By symmetry $T=X/D$ is doubly stochastic.
We start the chain in its uniform stationary law. The observer sees the name of every
state except those in one specified set $H$, which all give the same
symbol. The data consist of the law of every finite observed word,
the order, the set $H$, the row total $D$ and the spectrum of $X$.
The simulator must reproduce \emph{every row of the full transition
matrix}, including transitions involving states in $H$.

Fix $a,b\in\Z_{>0}$ with $ab=D$. An encoder sees the starting state
and one uniform draw from $a$ possibilities. It sends one of $w$
messages. A decoder sees the message and an independent uniform draw
from $b$ possibilities, and outputs the next state. Both maps are
deterministic given their arguments. Counting the draws assigned
to each message and each output shows that the least possible $w$ is
the least width in
\[
 X=AB,\qquad A,B\ge0\ \text{integral},\qquad
 A\1=a\1,\quad B\1=b\1.
\]
Conversely, assigning consecutive sets of draw outcomes of the indicated
sizes realizes every such product. In particular $\rk X$ is a lower
bound. With arbitrary private randomness the corresponding minimum
is real nonnegative rank \cite[Proposition 26]{Li}.

Equivalence under changes of hidden coordinates is classical in
aggregated Markov models \cite{Kienker,BP}. Our reflection below
uses the same orthogonal block as the switching construction of
Godsil and McKay \cite[\S2]{GM}. The issue here is whether equivalent
systems can have different exact widths at fixed $a,b$.

\begin{theorem}\label{thm:sensors}
\textup{(i)} For $|H|\le2$, the data determine $X$ up to a permutation
of the pooled states. In fact, keep $n,H,D$ fixed and omit the spectrum.
For $|H|=2$, let $v_1,v_2$ be the columns of the pooled pair restricted
to the visible rows. If $v_1\ne v_2$, words of length at most four
suffice. If $v_1=v_2$, let $r$ be the common row sum within the pooled
block. Exactly $r-1$ matrices give the same word law, even with words
of all lengths. The trace of $X$ resolves this ambiguity.

\smallskip
\noindent\textup{(ii)} For every $m\ge1$ there are infinitely many pairs
$X_+,X_-$ of order $n=3m+3$ with the same data for $|H|=3$, including
the spectrum. With common draw sizes $(a,b)$ satisfying $ab=D$,
the minimum message counts are respectively
\[
              \rk X_+=3,\qquad \rk X_-=4.
\]
With draw sizes $(a,3b)$ both transition matrices require exactly
three messages. Each matrix has distinct rows, is positive semidefinite,
and has ordinary and real nonnegative rank three. The singular values
agree, as do the diagonal entries of all corresponding powers.
For $n=6$ one may take $(a,b)=(9,20)$.
\end{theorem}

The draw sizes count equiprobable outcomes. Tripling the second
draw space replaces $X_-/D$ by $(3X_-)/(3D)$, leaving every
transition probability unchanged. The minimum concerns one
transition from a known starting state.

\begin{proof}
\emph{At most two pooled states.} Only the case $|H|=2$ needs proof.
Write
\[
 X=\begin{pmatrix}U&V\\V\tr&W\end{pmatrix},\qquad V=[v_1\ v_2],
\]
with $W$ of order two. For individually visible states $i,j$ the
probability of observing $i$ and then $j$ at lag $\ell$ is
$(X^\ell)_{ij}/(nD^\ell)$. Thus lags one and two give $U$ and
$U^2+VV\tr$, hence $VV\tr$. The row sums give $s=v_1+v_2=D\1-U\1$. The identity
\[
 (v_1-v_2)(v_1-v_2)\tr=2VV\tr-ss\tr
\]
recovers the difference up to sign, hence the columns up to exchange.
Write $r_1,r_2$ for the row sums of $W$, now known by subtraction,
and $s_0=W_{12}$. The probability of the word $(i,H,H,j)$, multiplied
by $nD^3$, is the $(i,j)$ entry of
\[
 VWV\tr=r_1v_1v_1\tr+r_2v_2v_2\tr
       -s_0(v_1-v_2)(v_1-v_2)\tr .
\]
If the columns differ, a diagonal entry where they differ determines
$s_0$, hence all of $W$.

Otherwise $r_1=r_2=r$. From either pooled state the probability of
each next visible label is the same, and the probability of remaining
pooled is $r/D$. Thus the labels themselves form a Markov chain
independent of $s_0$. Positivity and integrality give exactly the choices
$1\le s_0\le r-1$. Each yields a different matrix, unchanged by
exchanging the pair. For $r=2$ there is just one choice. In general
$\operatorname{tr}X-\operatorname{tr}U=2r-2s_0$ determines $s_0$.
This includes $n=2$, with $r=D$ and the visible block empty.

\emph{Construction with three pooled states.}
Put $k=\max(3,3m-1)$ and choose an integer $q\ge k(k-2)$. Set
\[
 N=k(3q+1),\quad D=nN,\quad a=3k,\quad b=(m+1)(3q+1).
\]
Use the triples of planar points
\[
 P=\bvec{1&0\\0&1\\-1&-1},\qquad
 R=\bvec{-2&0\\-1&2\\3&-2}.
\]
Form $Y_\pm$ by stacking $(1+3j)P$, $0\le j<m$ in increasing
order, followed by $\pm R$. The last three states form $H$. Let
\[
 X_\pm=NJ_n+Y_\pm Y_\pm\tr .
\]
The triples are centered and the points within each configuration
are distinct. The first triple spans the plane. Thus the matrices
have row sum $D$, distinct rows and rank three. Both are positive
semidefinite and each entry is at least $N-2k^2>0$.
The entries of the first row over $H$ are $N-2,N-1,N+3$ for
$X_+$ and $N+2,N+1,N-3$ for $X_-$. Their multisets differ,
so no permutation of $H$ gives the other matrix.

\emph{The two difference lattices.}
In $Y_+$ every row $(x,y)$ has $x+y\equiv1\pmod3$. All
differences therefore lie in the index-three lattice given by
$x+y\equiv0\pmod3$. The two differences based at $(1,0)$ in
the first triangle have determinant of absolute value three, so
$d(Y_+)=3$. In $Y_-$ the differences from $(1,0)$ to $(0,1)$
and $(2,0)$ have determinant $-1$, giving $d(Y_-)=1$.
The same congruence that gives the first index will make the
three-message decoder integral.

\emph{What the observer sees.}
Put $S=\operatorname{diag}(I_{n-3},2J_3/3-I_3)$. This orthogonal
involution fixes $\1$ and sends $Y_+$ to $Y_-$. Consequently
$X_-=SX_+S$. For each output label $z$, its diagonal indicator
matrix $E_z$ commutes with $S$. The stationary probability of a word
$z_0,\ldots,z_l$ is
\[
 \frac1n\1\tr E_{z_0}T E_{z_1}\cdots T E_{z_l}\1.
\]
Conjugation leaves this scalar unchanged. Moreover $Y_\pm\tr\1=0$,
so for every $l\ge1$,
\[
 X_\pm^l=n^{l-1}N^lJ_n+(Y_\pm Y_\pm\tr)^l.
\]
The sign matrix $\Sigma=\operatorname{diag}(I_{n-3},-I_3)$
conjugates the two Gram matrices, hence also their powers.
Unlike $S$, it does not fix $\1$. Applying it only to the second
summand proves agreement of the two diagonal blocks for every power.

\emph{Three messages for the plus sign.}
Write $(x_i,y_i)$ for the rows of $Y_+$. Set
\[
 A_{i:}=(k+x_i,k+y_i,k-x_i-y_i),\qquad
 B_{:j}=(x_j+t_j,y_j+t_j,t_j)\tr,\qquad
 t_j=\frac{3q+1-x_j-y_j}{3}.
\]
The coordinate sums are $1$ modulo three. Each coordinate has
absolute value at most $k$, and $x_i+y_i\le k-1$. Each entry of $B$ has the form
$q+(1+z)/3$ with $z=2x_j-y_j$, $2y_j-x_j$ or $-x_j-y_j$.
As $z\ge-3k$ and $q\ge k$, all three entries are positive.
The scalar product is $x_ix_j+y_iy_j+k(x_j+y_j+3t_j)$, as required.
Centering gives
$\sum_j t_j=b$. The row sums of $A,B$ are $a,b$.

\emph{Four messages for the minus sign.}
Use $(x_i,y_i)$ from $Y_-$ instead. All coordinate bounds persist.
The same three-column formula, now allowing fractions, still works
over the nonnegative reals. The preceding positivity estimates do not require
the congruence. Thus both real nonnegative ranks are three.
Replacing $B$ by $3B$ clears the denominators and gives row
sums $3b$ while leaving the encoder unchanged. This gives three
messages at $(a,3b)$ for both signs, optimal by ordinary rank.

For an integral product let $e_j=1$ on the third row of each triple
and zero elsewhere, and put $u_j=q+e_j$. Take
\[
 \begin{aligned}
 A_{i:}&=(k+x_i,k+y_i,k-1-x_i-y_i,1),\\
 B_{:j}&=(x_j+u_j,y_j+u_j,u_j,
                  N-k(x_j+y_j)-(3k-1)u_j)\tr .
 \end{aligned}
\]
The last coordinate is $k+q-k(x_j+y_j)-(3k-1)e_j$.
When $e_j=0$ it is at least $q-k(k-2)$. Only this estimate
uses the full lower bound on $q$. When $e_j=1$ 
$x_j+y_j\le-1$ and the bound is $q-k+1$.
All other coordinates are nonnegative. Multiplication gives $X_-$.
Each row of $A$ sums to $a$. As $\sum_j u_j=b$, the first three
rows of $B$ sum to $b$, and the last sums to $nN-(3k-1)b=b$.

Finally the rows of $Y_-$ generate $\Z^2$ since they include
both coordinate vectors. The first triangle contains zero in its
interior, hence so does the full convex hull. Since $d(Y_-)=1$
and $G=I_2$, Lemma~\ref{lem:dir} would require $h\ge3$ and
$h\mid1$ for an integral nonnegative product of width three.
This excludes that width even without prescribed factor row sums.
The explicit product above supplies the matching upper bound.
\end{proof}

\begin{example}\label{ex:sensors}
For $m=1$, $k=q=3$ the draw sizes are $9$ and $20$.
Each matrix has nonzero eigenvalues $180,13\pm\sqrt{58}$, since
$Y_\pm\tr Y_\pm=\bvec{16&-7\\-7&10}$. From state 1, both chains
enter the reported category $H$ with probability $90/180$.
Conditional on this entry, the probability of landing in state 4
is $28/90$ for $X_+$ and $32/90$ for $X_-$. No length of reported
history distinguishes the models. Reporting state 4 separately
distinguishes them in one transition. With draw sizes $(9,60)$ three messages
suffice for either chain. The message count says nothing about the
minimal number of hidden states.
\end{example}

\section*{Research process and disclosure of AI use}
Jennifer Voitle directed the investigation, chose questions and
coordinated the rounds of proof and critical testing. OpenAI's
ChatGPT (Astra) and Anthropic's Claude (Fable) were used extensively
for discovery, proofs, computation, literature searches, writing
and review. AI systems generated much of the text and mathematics.
The supplement records the contributions and provides verification
code and data.

The two systems independently obtained the powers-of-three example
up to isometry and relabeling, the odd cycle criterion and the
least start $440$ in Proposition~\ref{prop:439}. Fable found the 50 sporadic
exceptions in the positive domain. Astra checked the list by a
separate enumeration, added the nonnegative boundary case and
characterized the larger pairing. Fable gave a lattice proof of the
zero-direction identities. Astra's determinant proof in
Proposition~\ref{prop:defect} also excludes zeros on supported inputs.
Fable checked selected proofs in successive reviews of the manuscript
and wrote separate verification code. Astra added the second enumeration
of all 51 sporadic exclusions described in Proposition~\ref{prop:439}. The review by Fable of the 18 December draft covered the main
proofs subject to the stated imports from the companion paper.
ChatGPT subsequently proposed the application in
Appendix~\ref{sec:observations} and supplied its proof and finite tests.
Claude (Opus~5) reviewed that appendix separately and suggested
the four-letter recovery argument and the comparison of the two
lattice indices. ChatGPT checked these suggestions, treated the
equal-column boundary case and revised the proof. Neon subsequently
provided a blind AI review of the 20 December draft. ChatGPT checked
the reported discrepancies against the manuscript, clarified several
proofs and expanded the discussion of Theorem~\ref{thm:sensors}.
Neon suggested interpreting the example at $439$ through the interaction
of arithmetic and geometry. ChatGPT developed the feasibility margin
and supplied its verification code. At the author's request ChatGPT added the midpoint illustration and its exact check. The manuscript has not undergone
external peer review.

\end{document}